\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[a4paper,textwidth=157mm,textheight=234mm,centering,headsep=6mm,headheight=14pt,footskip=10mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{inkblue}{RGB}{26,68,99}
\definecolor{ochre}{RGB}{149,69,24}
\usepackage[unicode,colorlinks,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,pdfauthor={James Chang},
  pdfkeywords={pivot Gray code, spanning tree, rooted forest, Hamilton path},
  pdftitle={Pivot Gray codes for spanning trees},
  pdfsubject={Hamilton paths in graphs of rooted spanning trees}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\HH}{\mathsf H}
\newcommand{\LL}{\mathsf L}
\newcommand{\RR}{\mathsf R}
\newcommand{\EE}{\mathsf E}
\newcommand{\DD}{\mathsf D}
\newcommand{\toarc}{\mathbin{\to}}
\newcommand{\fromto}{\mathbin{\leadsto}}
\newcommand{\casehead}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\blabel}[1]{\textup{(#1)}}

\date{}
\allowdisplaybreaks[1]
\begin{document}
\title{Pivot Gray codes for spanning trees}
\author{James Chang}
\begin{abstract}
For any fixed root of a finite connected undirected graph, we prove that
the spanning trees can be listed once each, with consecutive trees
differing only in the parent edge of one vertex. The two exchanged edges
share that vertex, so the listing is a pivot Gray code. This answers a
question of Bonamy, Hoffmann, Legrand-Duchesne and Rote. The result also
holds for multigraphs with distinguishable parallel edges.
We reduce the problem to listing valid parent assignments on a
bidirected path with two exits and arbitrary additional arcs, with the
start and end of the listing prescribed. Fixing the parent choices
outside a shorter path divides the assignments into rows. Some rows
cannot be traversed between the prescribed ends. We set aside part of
each such row and use a separate ordering to find where to insert
those states as a detour.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Deleting an edge of a spanning tree leaves two components. If we
rejoin them with a new edge sharing an endpoint with the deleted edge,
the exchange is called a \emph{pivot}. A \emph{pivot Gray code} lists all
spanning trees exactly once, using a pivot at each step. Bonamy, Hoffmann,
Legrand-Duchesne and Rote~\cite[Problem~1]{bhlr} ask whether every
connected graph admits such a code.

We prove a stronger statement with a fixed root $s$. The \emph{parent} of $v\ne s$
is the next vertex on the tree path from $v$ to $s$. After deleting
the edge from $v$ to its parent, reattach $v$ by a new edge to
the component containing $s$. Only the parent edge of $v$ changes:
the detached component is still oriented towards $v$.

\begin{theorem}\label{thm:main}
Let $G$ be a finite connected undirected graph and $s\in V(G)$.
Orient each spanning tree towards $s$. There is a listing of all
these trees in which consecutive trees differ in the outgoing edge
of exactly one vertex.
\end{theorem}

On the triangle rooted at $0$, the three trees have the following
pairs of parents, in order of vertices $1,2$:
\[
                   (0,1),\quad (0,0),\quad (2,0).
\]
First $2$ changes its parent from $1$ to $0$; then $1$ changes
its parent from $0$ to $2$.
Reversing the order of these two moves would pass through $(2,1)$,
in which neither vertex reaches the root.

Equivalently, in the graph of spanning trees joined by these rooted
moves, we seek a \emph{Hamilton path}, a path visiting every vertex
once. Such a path is also a Hamilton path when all pivots are allowed.
A single vertex counts as a path. Parallel edges are allowed and
distinguished, so a change of parent edge need not change the parent
vertex. Loops can be discarded.

For unrestricted edge exchanges, Cummins~\cite{Cummins} proved
a Hamilton cycle theorem. The usual deletion--contraction argument
for such exchanges encounters a difficulty for pivots: contracting
an edge $uv$ can make disjoint edges $xu$ and $vy$ incident.
An exchange between them after contraction need not lift to a pivot.
Cameron, Grubb and Sawada~\cite{CGS} discussed this difficulty
and constructed pivot Gray codes for fans. Behrooznia and
M\"utze~\cite{BM} treated outerplanar triangulations, and Liu,
Wong, Lam and Im~\cite{LWLI} gave a constant amortized time algorithm
for complete graphs.

The rooted version is related to Knuth's question on arborescences
in directed graphs~\cite[Exercise 7.2.1.6--102]{Knuth}. We direct
arcs \emph{towards} the root; reversing all arcs gives the convention
in~\cite{bhlr}. For tournaments the directed question was settled
in~\cite{bhlr}; see also Liu and Wong~\cite{LW} for complete digraphs
and split digraphs. Our argument uses both directions of the edges
of a path. It neither treats arbitrary directed graphs nor requires
the last and first trees in the listing to be adjacent.

\subsection{The path with two exits}
The triangle suggests writing a tree as a list of choices, one
at each vertex other than the root. It also shows exactly what
can go wrong with these choices: a directed cycle.

All graphs are finite. A \emph{parent assignment} chooses one outgoing
arc at each nonroot of a directed multigraph with a specified set of
roots. The assignment is \emph{valid} if following
these arcs from any vertex eventually reaches a root, or equivalently
if no directed cycle occurs. The roots make no choices. We regard
an arc as a label attached to its tail, and always retain the label
when we change its head in an auxiliary graph. The \emph{assignment
graph} has the valid assignments as vertices, with two adjacent if
they differ in exactly one label. We call its vertices \emph{states}.
A listing is a Hamilton path in this graph. We write $u\fromto v$ for a listing with
the indicated ends, reserving $i\toarc j$ for an arc.

Consider first a path with both directions available on every
edge. Either end may point to the root. It is convenient to draw
the same root $0$ at both ends:
\[
               0\longleftarrow 1\longleftrightarrow 2
               \longleftrightarrow\cdots\longleftrightarrow n
               \longrightarrow 0 .
\]
More precisely, for $n\ge1$ we prescribe the following labels:
\[
   \ell_i:i\toarc i-1\quad(1\le i\le n),\qquad
   r_i:i\toarc i+1\quad(1\le i<n),\qquad r_n:n\toarc0 .
\]
When $n=1$, the two labels to $0$ are distinct.
We call this a \emph{full line}.
Any further arcs from the nonroots to vertices of the line or to
$0$ are allowed. We discard loops, which cannot occur in a valid
assignment. The choices are \emph{simple} when no two labels at a
given tail have the same head. A label to $0$ is an \emph{exit}. The states
$\LL$ and $\RR$ use all the $\ell_i$ and all the $r_i$, respectively.

With no further arcs, a right step immediately followed by a left
step would form a two-cycle. Thus the valid words are exactly a
block of left steps followed by a block of right steps. Moving
the division one place at a time lists them from $\LL$ to $\RR$.
Extra arcs destroy this description. The two ends of the listing,
however, can be kept.

\begin{theorem}[The line theorem]\label{thm:line}
Every full line admits a listing $\LL\fromto\RR$.
\end{theorem}

\begin{example}\label{ex:diamond}
Add the chord $13$ to the cycle $01230$ and orient each edge both
ways. Write the parent of $i$ in position $i$. In
Figure~\ref{fig:diamond}, the step $012$ to $011$ reattaches $3$
to $1$. Now $2$ may point to $3$, giving $031$. It could not
have done so at $012$, since $3$ then pointed to $2$. Notice
that $2$ points to $1$ in positions $1,2,5,6$ of this listing:
the states with a fixed parent need not occur consecutively.
\end{example}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,each node/.style={inner sep=1.6pt},
  vertex/.style={circle,draw=inkblue,fill=white,minimum size=5.5mm},
  pt/.style={rectangle,rounded corners=2pt,draw=inkblue!55,fill=inkblue!4,
            minimum height=6.2mm,minimum width=9mm,font=\small\ttfamily}]
\draw[thick] (0,0.83) -- (-.86,0) -- (0,-.83) -- (.86,0) -- cycle (-.86,0)--(.86,0);
\foreach \x/\y/\v in {0/.83/0,-.86/0/1,0/-.83/2,.86/0/3}
 \node[vertex] at (\x,\y) {$\v$};
\foreach \i/\v in {0/012,1/011,2/031,3/030,4/010,5/310,6/330,7/230}
 \node[pt] (v\i) at (2.1+1.4*\i,0) {\v};
\foreach \i/\j/\v in {0/1/3,1/2/2,2/3/3,3/4/2,4/5/1,5/6/2,6/7/1}
 \draw[-{Stealth[length=1.2mm]},inkblue] (v\i) -- node[above,font=\scriptsize] {$\v$} (v\j);
\node[below=2pt of v0] {$\LL$};\node[below=2pt of v7] {$\RR$};
\end{tikzpicture}
\caption{The graph $K_4-02$ and a rooted listing. The label above
each arrow is the vertex whose parent changes.}
\label{fig:diamond}
\end{figure}

\subsection{Projection onto a set of vertices}\label{sec:projection}
Why prescribe the two ends in \thm{thm:line}? Imagine fixing all
parents outside a path. The remaining choices depend on what we
fixed, but the two ways of following the path out at one end do
not. They let us pass from one set of fixed choices to the next.

Let $I$ be a set of nonroots. Temporarily make its members roots by
forgetting their parents. Fix a valid assignment $y$ of the remaining
nonroots, called an \emph{exterior row}. For each label with tail in
$I$ follow its head along $y$ until the first visit to $I$ or to an
original root. We call the vertex reached its \emph{projected head}.
Identify the original roots with $0$ and discard projected loops.
Two labels with the same projected head remain distinct.

\casehead{Two rows of the four-cycle with a chord}
In Example~\ref{ex:diamond} take $I=\{1,3\}$. Only the parent of $2$ is
fixed. When $2$ points to $1$, the label $3\toarc2$ projects to
$3\toarc1$, just like the chord. The label $1\toarc2$ projects
to a loop. When $2$ points to $3$, the roles are reversed.
Here is a second listing of the same eight trees, this time
grouped into rows. Read the top row from left to right and the
bottom row from right to left.
\[
\begin{array}{c|cccc}
  &\LL &&&\RR\\ \hline
 2\toarc1 &011&012&010&310\\
 2\toarc3 &031&030&230&330
\end{array}
\]
The headings refer only to positions $1$ and $3$. At the turn
from $310$ to $330$ these positions agree, so the only change is
at $2$. Within the top row, the change from $011$ to $012$ is a
real move even though the projected head at $3$ stays the same.

\casehead{The projection rule}
The states over $y$ are exactly the valid assignments on this
projected system. Indeed, a directed cycle must visit $I$, since
$y$ has no cycle. Its successive visits give a projected cycle.
Conversely a projected cycle expands to a directed closed walk,
which contains a cycle.
Within a row adjacency is unaltered. In two adjacent rows any
common choice of the \emph{original} labels on $I$ gives adjacent
states, even if some of their projected heads differ. This is why
we record the original labels at the ends of a row.

In particular, to \emph{contract} a fixed choice $v\toarc w$,
delete $v$ and redirect each label formerly pointing to $v$ to
$w$. This is projection onto all nonroots except $v$. When a
projection is understood, a \emph{genuine exit} is a label that
was already an exit before that projection.

To pass from the line theorem to general graphs, we must find a
path with the required exits and list the exterior rows. Allowing several
roots makes the second task another instance of the same problem.

\begin{proof}[Proof of \thm{thm:main} from \thm{thm:line}]
Replace each edge by its two orientations. For any nonempty
$S\subseteq V(G)$ the valid assignments with roots $S$ correspond
to spanning forests with exactly one root per component, oriented
towards their roots. Indeed each selected arc joins vertices whose
trajectories reach the same root, and there is one selected edge
per nonroot. Such assignments exist: at each nonroot take an edge
that decreases the distance to $S$. We prove that they admit a listing by
induction on $|V(G)\setminus S|$. For $S=V(G)$ there is just the
empty assignment.

Otherwise choose, by connectivity, an edge $pv$ with $p\in S$ and $v\notin S$.
If $v\toarc p$ along this edge is forced, make $v$ a root, list by
induction and restore this arc throughout. Every assignment on
the enlarged root set extends in this way, since the restored
arc ends at a root.

If the arc is not forced, take an assignment using a different
arc at $v$. Prepend $pv$ to the trajectory from $v$ to its root.
The resulting walk has its ends in $S$ and its nonempty sequence
of internal vertices outside $S$, without repetitions. Let $I$
be the set of these vertices. The two ends may coincide. If $I$ consists of $v$ alone and both
ends agree, the walk uses two distinct parallel edges.

List the assignments with roots $S\cup I$ by induction.
In each exterior row, projection onto $I$ in the order of the walk
gives a full line. Both directions of every internal edge are
available, and the first and last edges give the prescribed exits.
Use \thm{thm:line} alternately forwards and backwards over the rows.
The original labels on $I$ agree at each join, so only one exterior
parent changes. The projection rule gives every assignment exactly
once. Taking $S=\{s\}$ proves the theorem.
\end{proof}

\subsection{The obstruction to listing one row at a time}
Write $\HH(n)$ for \thm{thm:line} at size $n$, with arbitrary
additional labelled arcs. We prove $\HH(n)$ by strong induction.
Cutting the line does not necessarily leave two shorter full lines.
For a cut after position $r$, the step $r\toarc r+1$ comes straight
back to $r$ in the all-left exterior row. It projects to a loop, and
the prefix may have no right exit at all.

In the remaining case of \sect{sec:reduction} we can choose a
proper prefix $1,\ldots,r$ with an arc $r\toarc1$. There are now
two states common to all rows. One is $\LL$, with all steps to
the left. In the other, denoted by $\EE$, vertex $1$ exits and
every other vertex follows the cycle $1,2,\ldots,r,1$. We try to
alternate listings between these two states.

Two things can prevent this. In one kind of row a parity condition
gives the wrong ending label. In the other, a clique is attached
through just one vertex: entering and leaving it would require
using that vertex twice. We remove a set of states from each
offending row and visit them as a detour from another row.

\sect{sec:paths} gives the path operations used in the proof.
In Sections~\ref{sec:classes} and~\ref{sec:hosts} a single order
determines how we join the rows, while an auxiliary order for
each relevant label finds neighbouring rows that can accommodate
the detours. The induction reduces to \prop{prop:C}, which
prescribes the ends of listings on shorter prefixes and is proved
in Sections~\ref{sec:twoends}--\ref{sec:cross}.

\section{Listings over a path}\label{sec:paths}

Suppose we have already ordered the states after forgetting one
parent. Above each state, the possible choices of the missing
parent form a \emph{clique}: any two choices are adjacent.
To move to the next state we must keep that parent unchanged.
The problem is to visit each clique in an order that leaves us
the right choice at the join.

We write a path in order, omitting an endpoint if it has just been written.
A one-vertex interval contributes its vertex; an empty index range
contributes nothing. When a coordinate is fixed, we
call the states with that value a \emph{layer}. A row may be a
single state of a smaller system or the whole set over that state;
the notation $(v,a)$ specifies label $a$ over base state $v$.

\subsection{Expanding parallel arcs and joining paths}
Suppose a path uses an arc $e$ which is to be replaced by several
parallel copies. In every maximal run of states using $e$, replace
each state by all its copies in a chosen order, reversing the order
at the next state. For example, three copies $a,b,c$ over successive
states $u,v$ give
\[
              (u,a),(u,b),(u,c),(v,c),(v,b),(v,a).
\]
At the middle step only the state below the copies changes. At a boundary of the run the changed label is
$e$ itself; hence the first or last copy of the run can be prescribed
freely, though not necessarily both. The same applies on a cycle if some state omits $e$. In a
full-line listing the two ends have no labels in common. Thus, for
$n\ge2$, we may first prove $\HH(n)$ for simple choices and restore
parallel arcs afterwards. For other pairs of ends we shall check
that no run receives two conflicting prescriptions.

We shall also use the following two variants.
\begin{enumerate}
\item If a copy is to be omitted at the last state of a run, order
the copies of the preceding state so as to enter the last state
on a retained label. This works when the beginning of the run is
free and at least one copy remains at its end. For a one-state run
simply visit the retained copies.
\item When each of $p$ consecutive rows is a clique on the same
set of at least three labels, prescribed entrance and exit labels
are possible for $p\ge2$, even if equal. Indeed, choose the $p+1$
successive boundary labels so that neighbours differ. Between the
prescribed ends, choose them successively, avoiding both neighbours
for the last choice. Traverse each clique between its two boundary
labels. For $p=1$ the two labels must differ.
\end{enumerate}

\casehead{Joining along two matched edges}
Let $uv$ lie on a path and $u'v'$ on a disjoint cycle, with $uu'$
and $vv'$ available. Delete $uv$ and $u'v'$. From $u$ cross to
$u'$, traverse the opened cycle to $v'$, and cross to $v$. We call
this operation a \emph{square splice}.
It preserves the ends of the path and uses every vertex of the
cycle. The same operation joins two cycles. In a sequence of splices
we specify which edge remains for the next one.

\subsection{Two universal choices}
Fix a Hamilton path $v_1,\ldots,v_N$ in a simple graph $M$. Over row $i$
put a clique containing two \emph{universal} labels $a,b$ and possibly
further, \emph{optional}, labels. Join equal labels over adjacent
vertices of $M$. We write $a_i=(v_i,a)$, and likewise for other
labels. The $a_i$ and the $b_i$ form two \emph{rails}. A
\emph{perimeter} on $[i,j]$ goes from $a_i$ up to $a_j$, crosses to
$b_j$ and returns to $b_i$, or uses the reverse order. On a single
row it uses the two universal vertices. To \emph{snake} through
successive rows is to enter each on one universal label and leave
on the other, inserting the available optional vertices between
them in any order.

A snake changes rails once per row. Starting at $a_1$, it ends
at $a_N$ for $N$ even and at $b_N$ for $N$ odd. With only the two
rails over a path this parity is forced: colour $a_i$ by the parity
of $i$ and $b_i$ by the opposite parity. Every edge changes colour,
and a path through all $2N$ vertices has an odd number of edges.
Figure~\ref{fig:rails} shows how one extra edge can change the answer.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.75cm,y=.96cm,font=\small,
  pt/.style={circle,fill=white,draw=inkblue,inner sep=1.5pt,minimum size=6mm},
  used/.style={inkblue,very thick,-{Stealth[length=1.6mm]}},
  skipedge/.style={ochre,very thick,-{Stealth[length=1.6mm]}}]
\foreach \p/\d in {l/0,r/4}{
\begin{scope}[shift={(\d,0)}]
\foreach \i in {1,2,3}{
  \node[pt] (\p a\i) at (\i,1) {$a_{\i}$};
  \node[pt] (\p b\i) at (\i,0) {$b_{\i}$};}
\end{scope}}
\foreach \u/\v in {la1/lb1,lb1/lb2,lb2/la2,la2/la3,la3/lb3,
                   ra1/ra2,ra2/rb2,rb2/rb1,rb3/ra3}
 \draw[used] (\u)--(\v);
\draw[skipedge] (rb1) to[bend right=25] (rb3);
\end{tikzpicture}
\caption{Two traversals of three rows. The snake on the left ends at
$b_3$. On the right the edge $b_1b_3$ permits a finish at $a_3$.}
\label{fig:rails}
\end{figure}

\begin{lemma}[Parity]\label{lem:parity}
If there are no optional vertices and $M$ is nonbipartite, there
is a listing between any specified universal labels at rows $1$ and
$N$. The same conclusion holds if the optional vertices induce a
connected graph and occur in at least two rows. In this latter case
one may require that a given optional vertex be adjacent in the
listing to a universal vertex of its row.
\end{lemma}
\begin{proof}
In the first case there is an edge $v_iv_j$, $i<j$, with $j-i$
even; otherwise the parity of the indices bipartitions $M$.
Instead of the ordinary snake on the odd number of rows from $i$
to $j$ we may use
\[
 a_i,\ldots,a_{j-1},b_{j-1},\ldots,b_i,b_j,a_j .
\]
Interchanging $a,b$ if necessary, this reverses the effect of the
snake on the ending label. The only step off the ordinary
ladder is $b_i b_j$, allowed by $v_i v_j\in E(M)$.

In the second case, reverse the row order if necessary so that the
specified optional vertex $z$ is in a row $i$ followed by another
option row. Let $j$ be the first such row after $i$. The idea
is to reach row $j$ without using either of its universal labels.
Reserve a simple path on optional vertices from $z$ to row $j$,
stopping on first arrival there. Snake through row $i$ inclusive,
inserting just the unreserved options. From the second universal vertex at $i$ take
$z$ and the reserved path, and visit the remaining options at $j$.
Take the perimeter from $j$ down to $i+1$ and back. Its initial
rail is free, so the snake on the remaining higher rows can finish
on either prescribed label. No intervening row strictly between
$i,j$ has options. The reserved path need not respect the row
order: all its vertices were set aside before snaking.
\end{proof}

A second use of the rails is to leave a row and return to it on a
different label. Here the location of the optional vertices matters
even when the parity of the row count does not.

\begin{lemma}[Returns to the first row]\label{lem:returns}
Suppose the optional vertices, if any, induce a connected graph.
\begin{enumerate}
\item\label{it:ret} There is a listing $a_1\fromto b_1$ if there
are no options, if the only option row is $N$, or if at least
two rows have options. In the latter case, if $z$ is any optional
vertex of row $1$, there is also a listing $a_1\fromto z$.
\item\label{it:entry} From $a_j$ in any row $j$ there is a listing
ending over row $1$ if the number of option rows is zero or at
least two. The same holds if the only option row is $1$.
\item\label{it:single} If $h$ is the only option row and $j\ne h$,
there is a listing from $a_j$ to an option at $h$. This also holds
if $j=h$ is an end row.
\end{enumerate}
\end{lemma}
\begin{proof}
For~\blabel{\ref{it:ret}} the first two cases are perimeters with
any options inserted at the turn. Otherwise let $i<k$ be the first
and last option rows. Choose a simple path of options from $i$ to
$k$, trimming it at the last visit to $i$ before first reaching $k$.
Go from $a_1$ to $a_i$, take the unused options at $i$, the chosen
path and the unused options at $k$. Use the perimeter from $k$ to
$N$ and back. Snake down through $k-1,\ldots,i+1$, inserting the
unused options. The choice of initial rail at $k$ lets us arrive
at $b_i$ and return to $b_1$.

For the prescribed optional end start instead at $z$ in row $1$,
follow a simple optional path to its first visit to $k$, and use
the remaining options there. Follow the same perimeter and descending
snake, choosing to arrive at $b_1$. Visit any unused options of
row $1$ and end at $a_1$. Reversing gives the assertion.

For~\blabel{\ref{it:entry}}, if there is no option in $[j,N]$,
use its perimeter and then snake down through the lower rows.
If all options lie in $[j,N]$ and occupy at least two rows, use
part~\blabel{\ref{it:ret}} on that interval and again snake down.
If options occur only in row $1$ and $j=1$, take a perimeter and
finish with the options there. Otherwise let $i<j$ be the last
option row below $j$, and let
$k\ge j$ be the last option row. Reserve a simple optional path from
$k$ to $i$, trimmed as before. Starting at $a_j$, snake through
$j,\ldots,k-1$, use the perimeter on $[k,N]$, and take the unused
options at $k$, the reserved path and the remaining options at $i$.
Use the perimeter from $i$ to $j-1$ and back, then snake down to
row $1$. The open interval $(i,j)$ has no options.

For~\blabel{\ref{it:single}}, use the perimeter from $j$ towards
the end away from $h$, snake through the rows strictly between $j$
and $h$, and use the other perimeter starting at $h$. Finish with
all its options. For $j=h$ an end row one perimeter suffices.
\end{proof}

We shall sometimes need to traverse a prescribed extra path between
two vertices in one copy of a graph.
With no options the two rails and their rungs give the Cartesian
product $M\square K_2$: two copies of $M$ with corresponding vertices
joined.
\begin{lemma}[A prescribed path between two rungs]\label{lem:chord}
Let $v_1,\ldots,v_N$ be a Hamilton path of $M$, with
$v_jv_N\in E(M)$ for some $1<j<N$. Add to $M\square K_2$ a path
from $(v_1,1)$ to $(v_j,1)$ with new internal vertices. There is
a listing from $(v_1,0)$ to $(v_N,1)$ using this entire path.
\end{lemma}
\begin{proof}
Cross at $v_1$, use the added path, descend in copy $1$ to $v_2$,
cross to copy $0$ and ascend to $v_j$. Use the edge to $v_N$ in
copy $0$, descend to $v_{j+1}$, cross, and ascend in copy $1$ to
$v_N$. Each copy of the two intervals $[2,j]$ and $[j+1,N]$ has
been traversed once.
\end{proof}

\section{Prescribed ends on shorter lines}\label{sec:reduction}

At $n=1$ the assignment graph is a clique. At $n=2$, after
merging parallel labels, it is the three-state path of the triangle
in \sect{sec:intro}. This proves the first two cases of
\thm{thm:line}. Fix $n\ge3$ and assume $\HH(j)$ for all $1\le j<n$.
We need some freedom to change the ends of these shorter listings.
For example, the last step of a prefix may lead out in one row but
not in the next.
A \emph{shorter line} has fewer than $n$ vertices other than the
root. We use the same notation on translated intervals. In particular,
when $1,\ldots,t$ are made temporary roots, the exterior left exit
is the step from $t+1$ to $t$.

\subsection{Inward states}
Point all vertices along the line towards position $i$ and take
an exit $e$ there. Write $\DD_i(e)$ for this \emph{inward state}: it
takes right steps before $i$, uses $e$ at $i$, and takes left
steps after $i$. We suppress $e$ when it is clear. Thus $\LL$
and $\RR$ are inward states. A \emph{forward jump} is an arc $i\toarc d$ with $d\ge i+2$; a backward jump is defined
by reflection.

\begin{lemma}[Duplicated exit]\label{lem:duplicate}
On a full line of size $k\le n$, two distinct exits at $k$ give
a listing between the two corresponding right states. The reflected
assertion holds at $1$.
\end{lemma}
\begin{proof}
For $k=1$ this is a clique. Otherwise make $k$ a temporary root.
Order the remaining full line from right to left by $\HH(k-1)$.
The two exits are universal choices at $k$. An additional choice at $k$ is
possible exactly when it is an exit or the trajectory from its head
avoids $k$. The set of rows permitting that choice, its \emph{support},
contains the last row and is connected: set the coordinates
$1,\ldots,k-1$ in increasing order to their left steps. Each change
gives the changed vertex a path to $0$ avoiding $k$ and does not
destroy any such path. All optional labels meet in the last row,
so \lem{lem:returns}\blabel{\ref{it:ret}} applies.
\end{proof}

\begin{lemma}[Internal exit]\label{lem:inward}
If a full line of size $k\le n$ has an exit at $1<i<k$, it admits
listings $\LL\fromto\RR$, $\DD_i\fromto\RR$ and $\LL\fromto\DD_i$.
\end{lemma}
\begin{proof}
Cut the line just beyond $i$. The exit $e$ at $i$ will serve as
a right exit for the prefix until the very last row, when we can
use the actual step to $i+1$.

Apply the projection rule with $I=[1,i]$. The exterior on $[i+1,k]$
is a shorter full line, which we list from left to right.
Each prefix is full by the given exit at $i$. Alternate
listings between $\LL$ and $\RR_e$ on the prefix, starting at
whichever of them is required. Their labels are independent of
the row. On the final row the step $d:i\toarc i+1$ projects to a
second exit at $i$. Finish at $\RR_d$ from $\LL$ by $\HH(i)$ or
from $\RR_e$ by \lem{lem:duplicate}. In particular the parity
of the row count imposes no restriction. This proves the first two
claims. Reflection and reversal give the third.
\end{proof}

We record the additional freedom used later to order blocks according
to the first departure from the right steps.
\begin{lemma}[Two prescribed inward states]\label{lem:inwardpair}
On a shorter full line, any two inward states at different positions
can be joined by a listing. If there are no forward jumps, this
also holds for two distinct inward states at the same position.
\end{lemma}
\begin{proof}
Let the exit positions be $p<q$. If $p=1$, prescribe its exit
as the left step and apply \lem{lem:inward} or the induction
hypothesis. Otherwise repeat the prefix construction of
\lem{lem:inward} through $p$, starting at its right state. List
the exterior from left to the inward state at $q$. This is
possible by \lem{lem:inward}, $\HH$ on the exterior, or
\lem{lem:duplicate} if $q=p+1$: the prescribed exit is different
from the exterior left step to $p$. At the finish $p+1$ leads
to the root, so the same duplicated-exit argument at $p$ applies.

For two different exits at the same position $p$ only $1<p<k$
needs proof. Make $p$ a root. With no forward jumps the part
$[1,p-1]$ cannot reach $[p+1,k]$ without visiting $p$. Hence
the base is a product of two full lines: an arc from the second
part to the first always leads to a root. Order the first from
right to left, and alternate listings of the second starting at
left. The initial row is the common restriction of the two inward
states. The two exits at $p$ are universal. The other choices
are connected through the row with the first part all left and
the second all right: correct the first part from left to right
and the second from right to left. Every changed vertex then
reaches $0$ without $p$. There is an option on the last row,
namely $p\toarc p-1$. Apply \lem{lem:returns}\blabel{\ref{it:ret}}.
\end{proof}

\subsection{Breaking a directed cycle}
A \emph{one-ended line} on $[1,k]$ has the two directions of each
consecutive pair and an exit at $1$, but it need not have an exit
at $k$. A \emph{closing label} is a distinguished $c:k\toarc1$.
It is separate from the left step when $k=2$. For an exit at $i$,
write $\EE_i$ for the state taking that exit and otherwise following
the cycle $1,2,\ldots,k,1$. We write $\EE=\EE_1$, using the specified
left exit. For $k=1$ disregard the closing loop and interpret a break
as one exit.

An inward state and a break at the same exit need not agree. On
four positions with an exit at $3$ and closing label $4\toarc1$,
the two parent words are
\[
                \DD_3=2303,\qquad \EE_3=2301.
\]
In the first word $4$ goes straight to $3$. In the second it goes
via $1$ and $2$ (Figure~\ref{fig:break}). The next lemma allows the break to occur anywhere
on a specified cycle. Later we must sometimes force it to occur
at $1$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,
  v/.style={circle,draw=inkblue,minimum size=5.6mm,inner sep=0pt},
  arc/.style={-{Stealth[length=1.6mm]},line width=.65pt,inkblue},
  alt/.style={arc,ochre,line width=.9pt}]
\foreach \shift/\kind in {0/D,7/E}{
 \begin{scope}[xshift=\shift cm]
  \foreach \i in {1,...,4} \node[v] (p\kind\i) at (1.18*\i,0) {$\i$};
  \node[v,rectangle,fill=inkblue!6] (p\kind0) at (3.54,1) {$0$};
  \node[anchor=east,inner sep=0pt] at (.48,0) {$\mathsf{\kind}_3$};
  \draw[arc] (p\kind1) -- (p\kind2);
  \draw[arc] (p\kind2) -- (p\kind3);
  \draw[arc] (p\kind3) -- (p\kind0);
 \end{scope}
}
\draw[alt] (pD4) -- (pD3);
\draw[alt] (pE4.south) .. controls +(0,-.85) and +(0,-.85) .. (pE1.south);
\end{tikzpicture}
\caption{Two ways to use the exit at $3$. Only the parent of $4$
differs. The closing label $4\toarc1$ belongs to the break on the right.}
\label{fig:break}
\end{figure}

\begin{lemma}[Partial cycle]\label{lem:partial}
A shorter one-ended line has a listing from $\LL$. Given a
distinguished $k\toarc x$ with $1\le x<k$, separate from the
ordinary left step, the listing can end at a state using all but
one of the labels of the cycle
\[
                x\toarc x+1\toarc\cdots\toarc k\toarc x .
\]
In particular, for $x=1$ it can end at some $\EE_i$.
\end{lemma}
\begin{proof}
Allow $x=k$ as a vacuous condition and induct on $k$. For $k=1$
use the exit clique. Let $t$ be the last position with an exit.
If $t=k$ use $\HH(k)$: the right state omits just the closing
label when $x<k$. If $t=1$, an exit at $1$ is forced.
For $x=1$ the remaining line is full via the closing label; for
$x>1$ use induction there. Expand the first-coordinate clique over
its listing, starting with the prescribed exit.

Suppose $1<t<k$. Make $[1,t]$ roots. The prefix in each row is
full via the exit at $t$. If $t<x$, apply the induction on $k$ to
the exterior and alternate the prefix listings. The entire cycle
is exterior. If $t\ge x$, the exterior is full with right exit
$k\toarc x$. List it from left to right. With an odd number of
rows the alternating prefix listings end through the exit at $t$,
as required. For $t=x$ either parity works, since in the last row
$t\toarc t+1$ projects to a loop.

There remains the case $x<t$ and an even number of rows. The final
row is entered at the right state through the exit at $t$. Delete
the label $d:t\toarc t+1$ in this row only. The remaining line
is full; list it from right to left. This accounts for every state of the row not using $d$.
Now switch the last left step to $d$, which projects to $t\toarc x$. With this choice fixed,
contract $t$ to $x$. The label $t-1\toarc t$ closes the shorter
cycle at $x$ (a loop if $t-1=x$). Apply the induction on $k$
starting at left. Restoring $d$ and the exterior steps gives exactly
the required cycle with one label missing. For $x=1$ the missing
label must have been replaced by an exit: all other vertices lead
to its tail along the cycle, so any other choice creates a cycle.
\end{proof}

\casehead{Two colours of roots}
Suppose the roots are red or blue. We can restrict the listing to
states in which $v$ reaches a blue root by a change of heads:
redirect every arc ending at a red root so that it ends at $v$.
The new assignments are exactly those satisfying the requirement.
Indeed, restoring the exits cannot create a cycle. Conversely, a
new cycle must use a redirected arc, so it must visit $v$. Such
a cycle forms exactly when the old trajectory from $v$ ended at red.
We shall use this rule also with just one distinguished exit of
a given colour.

\begin{corollary}\label{cor:colour}
In a shorter line with two absorbing roots, let the left step at
$1$ lead to the first root and the right step at $k$ to the second.
Fix $x$. Among states where $x$ reaches the first root there is
a listing from $\LL$ to a state adjacent to one where $x$ reaches
the second. Among the latter states there is a listing from $\RR$.
\end{corollary}
\begin{proof}
Redirect all exits to the second root to $x$, retaining their labels.
Apply \lem{lem:partial} with the old right exit as the closing label.
At the finish, restore the original heads and change the one missing
cycle step to its prescribed value. The trajectory from $x$ now ends
at the second root, so the change creates no cycle. When $x=k$ just
take the right exit there. Reflect for the other class.
\end{proof}

\begin{lemma}[Clockwise to right]\label{lem:ER}
On a shorter full line with a closing label there is a listing
$\EE\fromto\RR$.
\end{lemma}
\begin{proof}
More generally, in a shorter one-ended line with a closing label
one can start at $\EE$ and end at an inward state. For $k\ge2$,
if the last vertex has an exit, one can prescribe the right state
through any such exit. For $k=1$ take the exit clique in any order
beginning at the prescribed exit and ending at a distinct prescribed
exit if there is one; a singleton needs no change.

Induct on the size $k$ and let $t$ be the last position with an
exit. For $t=1$ remove the first vertex, list the remaining full
line from right to left, and alternate the orders of the exit clique
at $1$. For $1<t<k$ make $[1,t]$ roots. Order the exterior from
left to right through the closing label, choosing the initial
direction of the prefix listings so that the last row starts at
the right state through the exit at $t$. In this row $t\toarc t+1$
projects to $t\toarc1$, so the smaller assertion joins that state
to the clockwise break at $1$. Reverse the result. Its other end
is $\LL$ or $\DD_t$.

If $t=k$, start in the layer using $c:k\toarc1$. Contracting $k$
to $1$ gives a one-ended line of size $k-1$ with closing label
$k-1\toarc k$. Use the smaller assertion from its break at $1$
to an inward state at some $i<k$. Switch $c$ to the left step at
$k$; this gives the same inward state in the full line with $c$
deleted. That line has size $k<n$, so $\HH(k)$ or
\lem{lem:inward} completes the listing to $\RR$. The two layers
just traversed partition the states.
\end{proof}

\subsection{The choice of a prefix}
Return to size $n$. Merge parallel copies and apply
\lem{lem:inward} if any internal position has an exit. Otherwise
we seek a proper prefix with a closing label. We want this prefix
as long as possible, so that no exterior vertex can point directly
to $1$. First we dispose of endpoints with only two choices.

\begin{lemma}[An endpoint with two choices]\label{lem:binary}
If an endpoint has only its two prescribed choices, then $\HH(n)$
holds for this line.
\end{lemma}
\begin{proof}
By reflection take the endpoint to be $n$. Make $n$ a root and
put $m=n-1$. Partition the rows according as $m$ reaches $0$ or
$n$. In the first class both choices at $n$ are possible, since
$m$ avoids $n$; in the second, the step back to $m$ would create
a cycle.

In the first class redirect every exit into $n$ to $m$.
This gives a one-ended line. Traverse the listing of
\lem{lem:partial} starting at left with $n\toarc m$, switch to
$n\toarc0$ and return along its reverse. In the second class
$n\toarc0$ is forced. Redirect all exits to $0$ to $m$ instead
and reflect the order of the vertices. This gives a one-ended
line with closing label given by the old $1\toarc0$ and left
exit given by $m\toarc n$. The listing from \lem{lem:partial}
in reverse joins on: its clockwise break uses precisely the old
left steps except for one label leading to $n$. At the other end
we have the original $\RR$.
\end{proof}

\casehead{Arcs in both directions between the ends}
We may henceforth suppose that both endpoints have at least
three choices. If both $1\toarc n$ and $n\toarc1$ occur, partition the states
according as the exit used is the left one only, both, or the right
one only. The first class is a full line on $[2,n]$ rooted at $1$,
with right exit $n\toarc1$. List it from left to right and switch
$n$ to its exit. The middle class is a full line on $[2,n-1]$ with
both ends fixed outside it. List it from right to left, then change
$1$ to $1\toarc n$. The final class is a full line on $[1,n-1]$
rooted at $n$ and is entered at left. Its right state finishes
the listing. All three uses of the line theorem are at smaller sizes.

\casehead{Only the second vertex can point to the first}
Reflect if necessary so that $n\toarc1$ is absent. Suppose
only $2$ can point to $1$. We combine the first two choices,
recording the path followed by $2$: it either goes via $1$
or bypasses it. On $[2,n]$ replace the choices
at $2$ by
\[
 \{A_d:d\text{ is a head at }1,\ d\ne2\}\ \cup\
 \{B_b:b\text{ is a head at }2,\ b\ne1\},
\]
with heads $d,b$ respectively. This is a shorter full line with
left choice $A_0$ and right choice $B_3$ at $2$. An $A_d$ state lifts
uniquely to parents $(d,1)$ at the first pair. A $B_b$ state lifts
to $(d,b)$ for every possible $d$, since no vertex then points to
$1$. In a listing of the shorter line, every maximal run of $B$ states
can be traversed through its cliques with the boundary labels
prescribed by the neighbouring $A$ states, and with final label
$2$ at $\RR$. There are at least three labels by \lem{lem:binary}.
For a singleton run the prescribed labels differ: otherwise the
two neighbouring $A$ states would be identical, and the final
label $2$ cannot be prescribed by an $A$ state. This proves the
claim by the clique construction of \sect{sec:paths}.

\casehead{The remaining prefix}
For the rest of the induction we may thus take
\begin{equation}\label{eq:prefix}
 r=\max\{i:i\toarc1\text{ is available}\},\qquad
 3\le r<n .
\end{equation}
There are no internal exits in the original line, and at least
three choices at $1$. Crucially, an exterior trajectory cannot
enter $[1,r]$ for the first time at $1$.

\section{Active labels and exceptional rows}\label{sec:classes}

Fix the prefix $[1,r]$ of~\eqref{eq:prefix}. In each exterior row
we know how to start at $\LL$ and finish with a break somewhere on
the cycle, by \lem{lem:partial}. The break must be at the \emph{same}
place in adjacent rows if we are to change just an exterior parent.
We shall use the break at $1$, namely $\EE$.

The following proposition supplies these ends for most rows. Its
first assertion also specifies an edge into which a detour may be
inserted. On a first reading it suffices to note what changes on
that edge: only the first choice, with every later position pointing
right. We count exit labels separately even when their heads agree.

\begin{proposition}[The clockwise endpoint]\label{prop:C}
Let $3\le k<n$. In a one-ended line with a closing arc $c:k\toarc1$
there is a listing $\LL\fromto\EE$ in each of the following cases:
\begin{enumerate}
\item\label{it:c1} There is an exit at $k$ and a forward jump.
\item\label{it:c2} There is an exit at $k$ and an internal exit.
\item\label{it:c3} There is an internal exit but no exit at $k$,
and either there are at least three labels at $1$ or there are
no forward jumps.
\end{enumerate}
In case~\blabel{\ref{it:c1}}, for simple choices without internal
exits, one can require an edge changing the first label with
$2,\ldots,k$ pointing right through the exit at $k$. This can be
the penultimate edge followed by a change at $k$, except possibly
when $1\toarc k$ occurs and no $i\toarc k$ occurs for
$2\le i\le k-2$. In that exceptional case the marked edge still
exists if the only parallel copies allowed are of $k-1\toarc k$;
a prescribed copy can be used both on the edge and at $\EE$.
\end{proposition}

We defer the proof for lines with a right exit to
Sections~\ref{sec:twoends} and~\ref{sec:internal}, and for lines
without one to Sections~\ref{sec:oneend}--\ref{sec:cross}. In
particular, the proposition will use only $\HH(j)$ for $j<n$.

\casehead{A convention on parallel labels}
In all three cases a
state with $1\toarc2$ exists: follow the right steps up to an exit
other than the left one, then take left steps. Consequently the
occurrences of the left exit at the two prescribed ends are in
distinct runs. All other prescribed labels are disjoint. Thus
parallel copies can be restored after a construction, provided the
hypothesis used in the construction was retained. This argument
alone does not preserve a mark in a prescribed copy; we treat
that additional requirement separately in \sect{sec:hosts}.

\subsection{Two orders of the exterior assignments}
Make $[1,r]$ roots, with $r$ as in~\eqref{eq:prefix}. List the
exterior assignments from left to right by $\HH(n-r)$. This is
the \emph{main order}. Denote its last row, the all-right exterior
assignment, by $y^*$. Each projected prefix retains
\[
        a:1\toarc0,\qquad c:r\toarc1
\]
and all its left and right steps between consecutive vertices.
Every label of $1$ survives, since no exterior path first enters
the prefix at $1$. The two prefix states $\LL$ and $\EE$ therefore
have fixed original labels in all rows. In the last row the
boundary step $e_0:r\toarc r+1$ gives a right exit as well. We
shall alternate paths between $\LL$ and $\EE$ up to the last row,
and there finish through $e_0$ by $\HH(r)$ or \lem{lem:ER}.

An arc $b:i\toarc d$ with $i\le r<d$ is \emph{active} in $y$
if the exterior trajectory from $d$ reaches $0$ rather than the
prefix. Thus $b$ is an exit of the projected line in exactly the
rows in which it is active. We shall use a separate
\emph{auxiliary order} on these rows. It is tempting to obtain it by deleting
the inactive rows from the main order. This can destroy adjacency.

\casehead{Why a second order is needed}
Take $n=6$ with extra labels $1\toarc4$, $3\toarc1$, $4\toarc6$
and $6\toarc2$, so $r=3$. Write the parents of $4,5,6$ as a word.
One possible main order is
\[
        345,\ 340,\ 342,\ 362,\ 360,\ 660,\ 640,\ 642,\ 662,\ 562,\ 560 .
\]
Indeed the three coordinates have $3,2,3$ choices. Of the $18$
words, three contain the two-cycle on $4,5$, three the two-cycle
on $5,6$, and one the cycle $4,6,5,4$. These are disjoint exclusions.
The label $1\toarc4$ is active in $660,640,560$ only. But $640$
and $560$ differ twice. Reorder these rows as $560,660,640$ and
each pair of neighbours differs just once.

\begin{lemma}[Rows sharing an exit]\label{lem:active}
For each such label $b$, the exterior rows in which it is active
have a Hamilton ordering starting at $y^*$. Between any two adjacent
exterior rows all prefix labels whose projected heads change have
the same old head and the same new head, counting projected loops
before discarding them.
\end{lemma}
\begin{proof}
Redirect all exterior arcs into the prefix to $d$. By the two-colour
rule this selects exactly the active rows. Read the exterior in
reverse index order; it is a one-ended line with left exit $n\toarc0$.
Use \lem{lem:partial}. For the second assertion the exterior
assignments differ at one vertex, say $q$. A trajectory that never
reaches $q$ is unchanged. All other trajectories have the same
continuation from $q$ in the old row, and again in the new row.
\end{proof}

Thus two rows consecutive in an auxiliary order permit a transfer
whenever we keep the same prefix labels. We can use such a transfer
to leave one row and come back to it without changing the main order.

\subsection{A classification of the prefix rows}
There are two obstructions to the prescribed ends. The first is
the parity of a ladder, as in Figure~\ref{fig:rails}. For the second
we need a clique that can be identified in different rows.

Suppose $e$ at $r$ is active. Fix the right steps at $2,\ldots,r-1$
and the exit $e$ at $r$. Any first label is possible: its new head
is either $0$ or a vertex that follows these steps to $0$. Varying
the first label gives a clique $K_e$ with at least three vertices,
the same original choices in every row carrying $e$. A \emph{mark for $e$}
is any edge within $K_e$. We call a line \emph{bare} if it has
only its two prescribed choices at each position.

\begin{lemma}[The two exceptional row types]\label{lem:rowclass}
Every row other than $y^*$ admits a prefix listing
$\LL\fromto\EE$ except in the following two cases.
\begin{description}
\item[Type A.] The only exits are $a,b$ at $1$, and, with $1$ a
root, the line on $2,\ldots,r$ with right exit $c$ is bare.
Here $r$ is odd. Reserve the layer using $b$.
\item[Type F.] There are just two exits, $a$ at $1$ and $e$ at $r$.
There are no forward jumps and no duplicate right steps at
$2,\ldots,r-1$. At $1$ there are at least two labels pointing
to $2$. Reserve $K_e$, including the vertex with first label $a$.
\end{description}
In both exceptions the unreserved part has a listing
$\LL\fromto\EE$. Neither exception occurs at $y^*$.
\end{lemma}

\begin{proof}
\casehead{All exits at the first vertex}
If only $1$ has exits it must use one of them. The row is a product
of a clique on these exits with the full line $M$ on $2,\ldots,r$,
whose extreme steps both lead to $1$. Use $\HH(r-1)$ on $M$.
For one exit this listing already has the required ends. For at least three use the
clique construction of \sect{sec:paths} with label $a$ prescribed
at both ends; the base has at least two states. For two exits
use a snake when the number of base
states is even, or \lem{lem:parity} when $M$ is nonbipartite. Any
additional label of $M$ gives a triangle: fix all earlier positions
to the left and all later ones to the right, and vary the label
at its tail. Thus only the bare line remains. Its $r-1$ positions allow $r$
cuts between left and right steps. Only consecutive cuts differ in
one choice, so the base is a path on $r$ vertices. For $r$ odd
this is type A. Keep its $a$ copy and reserve its $b$ copy.

\casehead{An exit beyond the first vertex}
An internal exit is covered by \prop{prop:C}, since all first
labels survive. Suppose now that the only exit positions are $1,r$.
A forward jump is covered by the same proposition. Without a forward
jump the first departure from the right steps on a trajectory
starting at $2$ and avoiding $1$ must be an exit at $r$: any
backward step to a vertex at least $2$ would form a cycle.
In other words, $1\toarc2$ is possible precisely over the choices
that go all the way right from $2$ and then exit at $r$.

We give the constructions for this last situation in detail because
we shall need marks in them. Fixing $1$ at $a$ gives a base $M$ on
$2,\ldots,r$ with right exit $c$; the actual exits at $r$ are
additional copies of that exit in $M$.

\casehead{Two exits at $1$}
Keep just two exits $a,b$ at $1$, one label $j:1\toarc2$, one exit
$e$ at $r$, and no other parallel copies. Choose a left-to-right
listing of $M$ whose last two states take the right steps through
$e$ and $c$, respectively: delete $e$, apply $\HH(r-1)$, then
expand the runs of $c$ in the indicated final order. The label
$j$ is possible only over the penultimate state. Use a snake on
$a,b$, inserting $j$ between these labels there. If the ending
label would be $b$, correct the parity strictly before those last
two rows. Indeed the three choices $r\toarc r-1,c,e$ with the
other positions of $M$ pointing left give a triangle there, since
$r\ge3$. Apply the even-distance chord of \lem{lem:parity} in
that segment. This yields a listing with a horizontal three-vertex
path on $a,j,b$ in $K_e$.

\casehead{One exit at $1$}
There are at least two copies of $1\toarc2$. For now retain one.
If there are two exits at $r$, retain those two; alternatively
retain one exit at $r$ and a doubled immediate right step at some
$i\in[2,r-1]$ if available. Suppress other parallel copies.
In either case there are exactly two base states admitting
$1\toarc2$. They can be made consecutive. For two exits at $r$,
expand $c$ to end with the two exit copies followed by $c$.
For a doubled right step first delete $e$, and expand that step
so that the two copies of the right state come last. Restore $e$
as a copy of $c$ in order $c,e$ on the penultimate state and
$e,c$ on the last one. Replace the edge between the two admissible
states by a detour through their two copies with $1\toarc2$.
This lists the whole row. Restore suppressed labels by runs.

If neither duplication is available we are in type F. The only
states with first choice different from $a$ belong to $K_e$.
To list the remainder fix $a$, delete $e$, use $\HH(r-1)$ on
$M$ through $c$, then restore the $e$ copy of each $c$ state
except the final one. This is the omitted-copy construction of
\sect{sec:paths}; it removes precisely the $a$ vertex of $K_e$.

Finally, in $y^*$ the label $e_0$ is active, and the extra choice
at $1$ either remains a forward jump or becomes an exit. Neither
exception can occur.
\end{proof}

\casehead{Why both exceptions are necessary}
At $r=3$, type A gives the two rails over three rows on the left
of Figure~\ref{fig:rails}, but the required ends are $a_1,a_3$.
In general, in type A the two copies of the bare path form a bipartite graph
of even order, with $\LL$ and $\EE$ in the same part since $r$ is
odd. A Hamilton path on an even number of vertices in a bipartite
graph must end in opposite parts.

In type F only the vertex of $K_e$ with first label $a$ has a
neighbour outside the clique: any change at a later position
with $1$ pointing to $2$ would make a cycle. Neither prescribed
end lies in $K_e$, so a path between them cannot cover the clique
without repeating this vertex. By reserving the whole clique,
including the vertex with first label $a$, we can later enter
and leave it on any two distinct first labels.

\subsection{Insertion of the reserved paths and cliques}\label{sec:insert}
The reserved states do not have to be visited when we reach their
row in the main order. We only need an adjacent row containing two
suitable states from which to enter and leave the reserved set.

\casehead{Pairing the reserved paths}
For each $b$ separately, take the order of \lem{lem:active}.
In each maximal consecutive run of type A rows for $b$, form
pairs starting from the end. If one row is left, pair it with its
immediate predecessor $g$, which exists since $y^*$ comes first
and is not exceptional. For example, after a row $g$ followed
by three such rows $y_1,y_2,y_3$, pair $y_2$ with $y_3$ and
$y_1$ with $g$. The row $g$ is not of type F, since $b$ is active, and
cannot be of type A with a different label. We call $g$ a
\emph{host}. For a fixed $b$ it receives at most one such request.
Write $\LL_b,\EE_b$ for the common ends with $b$ replacing $a$.

For two paired A rows the two $b$ paths form a cycle by matching
their $\LL_b$ ends and their $\EE_b$ ends. Insert this cycle into
the $a$ path of one of the two rows by a square splice on any edge
of its bare path, including an end edge. For a request at a host
$g$ there are two possibilities.
\begin{enumerate}
\item \emph{Delete $b$ at $g$.} Remove this layer from the host
before constructing its main path. The removed layer has its own
listing $\LL_b\fromto\EE_b$ by $\HH(r-1)$, since fixing the active
exit $b$ makes $1$ a root for the remaining choices. Pair it with
the reserved layer of the A row as above, splicing on the A side.
Only the ends have to match between the two rows.
\item \emph{Keep $b$ at $g$.} Use a temporary edge
$\LL_b\EE_b$ in the host listing. Replace it by the two transfers
to the A row and the entire reserved path there. The temporary
edge itself need not be present in the assignment graph. Only
the two transfers and the intervening path are used in the final
listing.
\end{enumerate}

\casehead{Inserting the reserved cliques}
For each $e$ take the active order for $e$. For every
maximal run of type F rows with exit $e$, ask the preceding host
$g$ for a mark in $K_e$. This host cannot be of type A or of
type F for a different label. If the mark is $uv$, cross from
$u$ to its copy in the first reserved clique, visit that clique
ending at the copy of $v$, and cross back to $v$. The two transfers
change only the exterior parent. Insert each further clique on a
horizontal edge of the preceding clique path, that is, on an edge
changing only the first label. The size is at least three,
and distinct $e$ give disjoint cliques.

Each operation preserves the two ends of the main path in the
row where it is performed. The auxiliary orders are used only to
select adjacent pairs; two such rows need not be consecutive in
the main order. What remains is to satisfy all requests
\emph{at once} at any given host. In particular, deletion of $b$
must not remove a needed mark.

\section{Simultaneous insertions}\label{sec:hosts}

A host can receive a request to remove a layer with first label
$b$ and another request to use an edge of a clique $K_e$. If that
edge uses $b$, the two requests conflict. Example~\ref{ex:host}
below shows both requests reaching the same host.

We begin by constructing the needed marks when no first label
is deleted. We then decide which first labels to keep. We handle
$y^*$ separately, since there the listing must finish at the
right state rather than at a clockwise break.

\subsection{Preserving the marks}
Consider a nonfinal host $g$ with at least one request of type F.
In this subsection we keep all first labels. A mark must use the
\emph{original} right steps, not merely labels projecting to them.
For example, if a right step and a jump project to the same head,
the jump need not have that head in the adjacent exceptional row.

\casehead{A forward jump at the first vertex}
If some first label in $g$ is a forward jump to $h\ge3$, it pointed
to $2$ in the adjacent F row. By \lem{lem:active} the change of
heads was from $2$ to $h$, so the exits are unchanged. In particular
there is just one right exit $e$ and no internal exit. Of the
right steps at positions $2,\ldots,r-1$, only the step at $h-1$
can have acquired parallel copies.

If $h=r$ and there is no jump $i\toarc r$ for $2\le i\le r-2$,
keep all copies of the step at $r-1$ and simplify the rest.
The last assertion of \prop{prop:C} supplies a mark in $K_e$ using
the prescribed copy. In all other cases simplify and use the
penultimate edge supplied by \prop{prop:C}. Write the last three
states of the simplified listing as $p,q,\EE$, with $pq$ the
mark. When expanding the step at $h-1$, prescribe the ordinary copy
at the entrance to the block over $q$ and at the exit from the
block over $\EE$. Opposite orders on these two blocks achieve
this. Continue backwards in the run, so the block over $p$ ends
on that same copy and the edge to the block over $q$ is a mark.
The start of the run is free since $\LL$ lacks the step.
No other nonfirst label on that edge needs expansion. Restore
first labels last, retaining a horizontal edge in $K_e$.

\casehead{A repeated first choice}
If there is no forward jump out of $1$, all its labels point to $0$
or $2$, with one of these choices repeated. Whenever the simplified
problem is solved, restoring this choice last provides a mark in
\emph{every} $K_e$. Indeed the copy of the appropriate first label
over the designated right steps through each $e$ expands into a
clique path. This applies if there is an internal exit or a forward
jump elsewhere, by \prop{prop:C}. It applies also when there
is just one first exit and the construction in
\lem{lem:rowclass} uses a doubled right exit or a doubled right
step. In either case restore the extra copies of $1\toarc2$ last.

\casehead{Preserving a three-vertex block}
There remains the construction on $a,j,b$ in \lem{lem:rowclass}
when there are at least two exits at $1$. We record precisely how
to retain its three consecutive vertices over the right steps
through $e$. When expanding a right step of that block, treat the
three vertices as a unit. Over each copy visit the three letters
in a path, matching the last letter to the first over the next
copy. The original entrance and exit letters of the unit are
different, so the clique construction of \sect{sec:paths} applies.
Choose the last copy of the unit by working back from the prescribed
end $\EE$ of the run if necessary. The first copy is free, since
$\LL$ does not use this right step. Match the ordinary parts of
the run on the two sides. For the next expansion retain the unit
over the prescribed ordinary step. Finally expand $e$ itself in
the same way, now with both ends of its run free. This gives a
three-vertex block over the ordinary steps for each right exit.
Extra first labels may again be restored last: replacing a vertex
of a marked block by a clique path still leaves an edge in the
same $K_e$. We shall use this construction also with a temporary
edge outside the expanded runs.

\subsection{Hosts adjacent to a row of type A}
Now let a nonfinal host have one or more requests for first exits
$b$. In the adjacent A row, every label at $2,\ldots,r$ other than
the bare steps was a loop. By \lem{lem:active}, any extra nonloop
labels there in the host have a \emph{single} tail $i$ and a single
new head $h$: the common old head had to equal their tail.
Thus we need only consider four possibilities: no new label, one
new nonzero head, an internal exit, or an exit at $r$. First try
deleting all requested exits $b$. If this fails we keep one and
specify the temporary edge that its reserved path will replace.

\casehead{No extra label at $2,\ldots,r$}
Only exits can be used at $1$. The product with the bare path is
settled as in \lem{lem:rowclass}, unless just two exits $a,d$
remain. In that case keep one requested $b$ as well. On the $r$
positions of the bare path take
\[
 a_1,d_1,\ldots,d_r,b_r,\ \boxed{b_1},\
 \mathcal S_{2,r-1},a_r ,
\]
where the edge preceding the boxed vertex is temporary and
$\mathcal S_{2,r-1}$ is the snake on $b,a$ through $2,\ldots,r-1$
starting with $b_2,a_2$. Since $r$ is odd this ends at $a_{r-1}$.
There is no request for a right mark.

\casehead{An extra label with $h\ne0$}
No exit changed, so the first exits are exactly $a,b$.
After deleting $b$ fix $a$ and apply $\HH(r-1)$ to the base.

\casehead{An extra exit at $i<r$}
If at least three first labels remain, use
\prop{prop:C}\blabel{\ref{it:c3}}. Otherwise only $a,1\toarc2$
remain, and there are no forward jumps. The same assertion applies.

\casehead{An extra exit at $i=r$}
The only extra base labels are right exits. A forward jump out
of $1$ is covered after deletion by
\prop{prop:C}\blabel{\ref{it:c1}}. In this case no type F request
is possible: such a jump would force the first exits to be unchanged
from the F row, whereas the host has at least two. Without such a
jump, if at least two first exits remain use the three-vertex blocks
just constructed.

Suppose then that only $a$ would remain as a first exit. Keep one
requested $b$. Retain a single $j:1\toarc2$ and a single right
exit $e$. Order the base as in \lem{lem:rowclass}, with the right
states through $e,c$ in positions $M-1,M$. The only occurrence of
$j$ is in position $M-1$. Ascend on $a$ to that position, turn
there through $j$ and descend on $b$. The temporary edge then takes
us to the last position:
\begin{equation}\label{eq:host}
 a_1,\ldots,a_{M-1},j_{M-1},b_{M-1},\ldots,b_1,\
 \boxed{b_M},a_M .
\end{equation}
Again the edge into the box is temporary. The three-vertex block
at $M-1$ supplies a mark. Restore additional right exits by the
block construction and additional $j$ copies last. Neither end of
the temporary edge uses a right exit. This satisfies all requests.

\begin{example}\label{ex:host}
Consider a full line of size seven with extra labels
\[
 1\toarc5,\quad 3\toarc1,\quad 4\toarc6,\quad
 5\toarc2,\quad 5\toarc7,\quad 7\toarc3 .
\]
Here $r=3$. Denote the first choices by $a,j,b$ in order of
heads $0,2,5$, and write $c:3\toarc1$, $e:3\toarc4$.
Write the parents at $4,5,6,7$ as a word. The following are
orders of the rows in which $b$ and $e$, respectively, are active:
\[
\begin{array}{c|cccccccccc}
 b& 5670&5770&5750&6750&3750&3770&6770&6470&6670&3670\\
 e& 5670&5770&5750&6750&6770&6470&6670&6270&&
\end{array}
\]
For instance, activity forces $7\toarc0$; the other three choices
can then be read off by following the path from $5$ or $4$.
In the first order the A rows are $3750,3770,3670$, and in the
second the only F row is $6270$. The consecutive A rows
$3750,3770$ pair off. The predecessor of the remaining A row
and that of the F row coincide: $g=6670$ receives both requests, from $y=3670$ and $z=6270$. In $y$ the label $e$ is
a loop and $b$ an exit; in $z$ the label $e$ is an exit and $b$
points to $2$. In $g$ both are exits. Number the base choices
at $2,3$ in the order
\[
       (1,2),\ (1,c),\ (1,e),\ (3,e),\ (3,c).
\]
Figure~\ref{fig:host} shows the two insertions into~\eqref{eq:host}.
The mark $a_4j_4$ is replaced by a visit to $a_4,b_4,j_4$
in $z$, and the temporary edge $b_1b_5$ by a visit to $b_1,b_2,b_5$
in $y$. The paths left for $y$ and $z$ are $a_1,a_2,a_5$ and
$a_1,a_3,a_2,a_5$, respectively. The extended host path contains
$11+3+3=17$ states. With the two remaining paths this accounts for
all $24$ states of these three rows.
\end{example}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.08cm,y=.81cm,
  v/.style={circle,draw=inkblue,fill=white,minimum size=6.7mm,inner sep=.3pt,font=\small},
  w/.style={v,draw=ochre,fill=ochre!6},line join=round]
\foreach \i/\t in {1/a_1,2/a_2,3/a_3,4/a_4,5/j_4,6/b_4,7/b_3,8/b_2,9/b_1,10/b_5,11/a_5}
  \node[v] (v\i) at (\i,0) {$\t$};
\foreach \i/\j in {1/2,2/3,3/4,5/6,6/7,7/8,8/9,10/11}
  \draw[semithick,inkblue] (v\i)--(v\j);
\foreach \i/\x/\t in {1/3.66/a_4,2/4.5/b_4,3/5.34/j_4}
  \node[w] (z\i) at (\x,1.28) {$\t$};
\foreach \i/\x/\t in {1/8.66/b_1,2/9.5/b_2,3/10.34/b_5}
  \node[w] (y\i) at (\x,1.28) {$\t$};
\foreach \s/\i/\j in {z/4/5,y/9/10}{
 \draw[semithick,ochre] (\s1)--(\s2) (\s2)--(\s3);
 \draw[densely dashed,semithick] (v\i)--(\s1) (\s3)--(v\j);
}
\node[font=\small,anchor=east] at (.46,0) {$g$};
\node[font=\small,anchor=east] at (3.18,1.28) {$z$};
\node[font=\small,anchor=east] at (8.18,1.28) {$y$};
\end{tikzpicture}
\caption{A mark and a temporary edge in the same host.
Dashed edges change an exterior parent. The left detour visits
the reserved clique of $z$, the right one the reserved layer of $y$.}
\label{fig:host}
\end{figure}

\subsection{The last row}
In $y^*$ use $\HH(r)$ or \lem{lem:ER} to finish through $e_0$.
If there are only F requests, every extra first label must aim into
the exterior, since it projects to $2$ in an adjacent F row and
the original choices are simple. Thus these labels are exits in
$y^*$. Simplify them to $a$ and restore them last. This supplies all
marks, since the starting state prescribes $a$ but the finish does not.

If there is an A request, delete all the requested first exits
before applying $\HH(r)$ or \lem{lem:ER}. The ordinary first
exit and both designated right and closing labels are untouched.
There cannot also be an F request. Indeed, in the change from
$y^*$ to the A row the boundary step $e_0$ must become a loop.
If the changed exterior position is $q$, all labels into the
exterior with head at most $q$ now project to $r$, and those with
larger head still give exits. Thus every exterior head from $r$
is at most $q$, while the surviving $b$ has head $d>q$. In a
change from $y^*$ to an F row this $b$ would have to point to $2$.
The changed position would be at least $d$, redirecting every
exterior label from $r$ to $2$ and leaving no right exit.

\begin{proof}[Completion of the induction, assuming \prop{prop:C}]
Use the insertions of \sect{sec:insert} in the host paths just
constructed. Each deleted layer has its separate path; each retained
temporary edge has been replaced by an actual excursion. Marks for
different $e$ lie in disjoint cliques, and none is a temporary edge.
No exceptional row is itself a host. Hence all states occur once.
Now concatenate the main row paths in their original exterior
order. Consecutive ends use identical prefix labels, alternately
$\LL$ and $\EE$, and so change only the one exterior coordinate.
The first state is global $\LL$ and the last global $\RR$.
This proves $\HH(n)$ subject to \prop{prop:C}.
\end{proof}

\section{Two exit positions and a forward jump}\label{sec:twoends}

We prove \prop{prop:C}\blabel{\ref{it:c1}} when only $1,k$ have
exits. Assume simple choices, except that in the exceptional case
of the proposition we allow parallel copies of $k-1\toarc k$.
We keep these copies throughout that case.

Here the two prescribed states $\LL,\EE$ differ at $k$ as well
as at other positions. We separate the choice at $k$ from the
other $k-1$ choices. The two roots introduced below record exactly
which labels at $k$ would close a cycle. The aim is to change
the original first label immediately before the final change at
$k$; the direct jump in \sect{sec:direct} requires a different
placement of the mark.

\subsection{The two absorbing vertices}
Make $k$ a root, called blue, and call $0$ red. Put $m=k-1$ and
reverse the order of the remaining positions. The indexing in this
section is
\[
\begin{array}{c|cccc}
 \text{original} & k-1 & k-2 & \cdots & 1\\
 \text{reflected} &1&2&\cdots&m .
\end{array}
\]
In particular, changing the parent at $m$ changes the original
first label. The left step at $1$ goes to blue. In the reflected line the only red exit is
a label $\rho$ at $m$. Let $U$ be the all-right row, ending at red, and
$z$ the all-left row, ending at blue. In $z$ use the prescribed
copy of the blue exit. The possible parents at the old $k$ are
\[
 A\quad\text{(the red exit)},\qquad
 h\quad\text{if the label to reflected }h\text{ exists and }
 h\text{ reaches red}.
\]
In particular the labels to $1$ and $m$ exist, the latter
corresponding to $c$. If a proposed head reaches blue it leads back to $k$ and would
make a cycle. If it reaches red, the choice is valid. As usual
the choices over any row form a clique.

The label to $1$ is the original left step at $k$. Its availability
divides the rows into $V$, where $1$ reaches red, and $W$, where
$1$ reaches blue.

\casehead{Returning to the initial row in $V$}
On $V$ the labels $A,1$ are universal.
By the two-colour rule and \lem{lem:partial} the base has a listing
starting at $U$: redirect blue exits to $1$ and read the line
from $m$ down to $1$. Every other choice is supported at $U$ and
its support is connected to $U$ by setting $m,m-1,\ldots,1$ in
turn to their right steps. Each change preserves every red
trajectory's colour. Moreover every neighbour of $U$ in $V$ still
carries every choice: a change to a blue exit would send $1$ to
blue as well. Thus \lem{lem:returns}\blabel{\ref{it:ret}}, or
the single clique if $U$ is alone, gives a listing on $V$
\begin{equation}\label{eq:V}
           (U,1)\fromto (U,d)
             \qquad\text{for any available }d\ne1.
\end{equation}
Its first state is the original $\LL$.

\casehead{Separating the rows of $W$}
In $W$ redirect $\rho$ to $1$ to test membership, but always
test availability at the old $k$ using the original heads.
Separate the rows not using $\rho$, denoted $W^-$, from those
using it, denoted $W^+$. In $W^-$ no red exit remains, so only
$A$ is available. In $W^+$ we have fixed the redirected label
$m\toarc1$. Contract it and put $g=m-1$. The resulting one-ended
line on $[1,g]$ has closing label $g\toarc m$, now pointing to
$1$. When $g=1$ this label is a discarded loop. Let $x$ be its
all-left row with the
prescribed blue exit at $1$, and let $u$ be its clockwise break
at $1$ with that exit.

On $W^+$ the labels $A,m$ are universal, and $1$ is never
available. A further label $h$ is available precisely if its
trajectory before contraction reaches $m$ without visiting $1$.
All these optional vertices are connected through $u$: set $1$
to its blue exit and then $g,g-1,\ldots,2$ to their right steps.
Each changed suffix leads to $m$. No option occurs at $x$.
The required original finish is $(x,m)$: in the original indexing,
$1$ exits, $2,\ldots,k-1$ point right and $k$ takes $c$.

In summary, $V$ gives a path returning to $U$, $W^-$ has only
the choice $A$ at $k$, and $W^+$ has two universal choices $A,m$.
Two rows, one in $W^-$ and one in $W^+$, that agree on the
first $g$ choices can be joined above $A$ by changing just $m$.
Figure~\ref{fig:layers} shows where we use this change.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,
  block/.style={draw=inkblue,rounded corners=1.5pt,minimum height=7mm,
    inner xsep=4pt,minimum width=13mm,fill=inkblue!3},
  transfer/.style={-{Stealth[length=1.65mm]},inkblue,line width=.65pt},
  markmove/.style={-{Stealth[length=2mm]},ochre,line width=1.1pt},
  routestep/.style={above,inner sep=1.4pt,font=\scriptsize}]
\node[anchor=east] at (-.88,0) {(i)};
\node[anchor=east] at (-.88,-1.24) {(ii)};
\foreach \i/\y in {1/0,2/-1.24}{
  \node[block] (v\i) at (0,\y) {$V$};
  \node[block] (w\i) at (6.2,\y) {$W^-$};
}
\node[block,minimum width=5.1cm] (plus) at (10.65,0)
  {$W^+:\ (x,A)\leadsto(x,m)$};
\node[block] (off) at (3.1,-1.24) {$W^+\setminus\{x\}$};
\node[block] (xa) at (8.98,-1.24) {$(x,A)$};
\node[block] (xm) at (12.3,-1.24) {$(x,m)$};
\draw[transfer] (v1) -- node[routestep] {$m$} (w1);
\draw[transfer] (v2) -- node[routestep] {break} (off);
\draw[transfer] (off) -- node[routestep] {$m$} (w2);
\draw[markmove] (w1) -- node[routestep] {$m$} (plus);
\draw[markmove] (w2) -- node[routestep] {$m$} (xa);
\draw[transfer] (xa) -- node[routestep] {$k$} (xm);
\end{tikzpicture}
\caption{The two orders of the rows. Each arrow names the position
that changes. The heavy arrow gives the mark at reflected $m$,
the original first position. In the direct-jump case (i) the whole
listing of $W^+$ follows the mark; in (ii) only the change at $k$ remains.}
\label{fig:layers}
\end{figure}

\subsection{A direct jump and no intermediate blue exit}\label{sec:direct}
Suppose $1\toarc k$ occurs in original coordinates, but no
$i\toarc k$ for $2\le i\le k-2$. This is precisely the case in
which the blue exit positions in $W^-$ are $1,m$. Use $\HH(m)$
to list $W^-$ from $z$ to its all-right row through the blue exit
at $m$. The latter differs from $U$ only at $m$. In $W^+$ the
only exit position after contraction is $1$. Hence
\lem{lem:partial} gives a listing of the base from $x$ to a
clockwise break there, possibly with a different copy of its exit.
All options are available at this final row: the suffix follows
right steps to $m$ before contraction. Their supports are connected
as above, also when the first exit has several copies. Thus if
there is only one option row it is last, and
\lem{lem:returns}\blabel{\ref{it:ret}} always gives a listing
from $(x,A)$ to $(x,m)$. For $g=1$ there are no options: the
base is the exit clique and the same two-rail return applies.

Concatenate~\eqref{eq:V} with $d=A$, the reverse of the $W^-$
listing, and this $W^+$ listing. The first join changes $\rho$ to the blue exit at $m$ above $A$;
the second changes the left step at $m$ to $\rho$, again above $A$.
Both joins therefore change just the reflected coordinate $m$. In particular the join from $z$ to $(x,A)$
changes the original first label, while the other positions point
right through the original exit at $k$. At this join and at the
finish the blue exit at reflected $1$ is the prescribed copy.
The mark need not be next to the last edge: the entire $W^+$
listing follows it. Keeping the copies of the blue exit avoids
any constraint on the parity of that listing.

\subsection{A path through the rows without the red exit}
We now arrange to visit $W^-$ just before the last two states
$(x,A),(x,m)$. For this we need a path through $W^-$ whose ends
can be joined, by changing the choice at $m$ to $\rho$, to the
rows $x$ and $y\ne x$ of $W^+$. Call this change a projection
when it is legal: it is legal exactly when $1$ avoids $m$, so
that $1$ still reaches blue. All labels are now simple
in the original line. We have $g\ge2$, since for $k=3$ the only
forward jump was treated above.

If $m$ has a blue exit, some $1<q<m$ has one as well. Use
\lem{lem:inward} from $z$ to $\DD_q$ in $W^-$. The path of $1$
avoids $m$ at both ends, and the row $y$ obtained from $\DD_q$
is neither $x$ nor $u$: its first step points right.

Suppose $m$ has no blue exit and let $q<m$ be the last position
with one. Use \lem{lem:partial} without a cycle requirement from
$z$ to a row $T$. For $q=1$ the exit at $1$ is forced. For $q>1$
the proof of the lemma orders the exterior after $q$ and alternates
the prefix listings. Thus the prefix at $T$ is all left or all
right through the blue exit at $q$. In both cases $1$ avoids $m$,
and for $q>1$ the projection of $T$ is not $u$: either $2$ points
left or $1$ points right. If this projection differs from $x$,
use it as $y$.

\casehead{Both ends project to $x$}
Now suppose the projection of $T$ is $x$. Then $z,T$ differ
only at $m$. We can join them to make a
cycle and open it at a different edge. First we verify that there
is a third row. Indeed
an original forward jump from a position other than the first
changes a reflected coordinate other than $m$ in $z$ to a smaller
index or to blue. A jump from the original first position instead
allows $m$ to point to an index at most $m-2$, after which $m-1$
can point to $m$. Close the path by $Tz$ and cut it at its first
edge changing a coordinate other than $m$. The first end still
projects to $x$. At the other end $1$ still uses its blue exit:
at the first end all other positions led to $1$, including $m$
since it has no blue exit. Changing $1$ to any of them would
create a cycle. Both ends
therefore permit the switch to $\rho$, and the new projection
$y$ is a neighbour of $x$. For $g\ge3$ it is not $u$, since $x,u$
differ in $g-1$ positions.

\subsection{The rows with the red exit}
It remains to join the return at $U$ to $(y,A)$ while covering
$W^+$ except for the two states over $x$. Construct this part
backwards.

Use \lem{lem:partial} on the contracted base of $W^+$ to obtain
a path from $x$ to a clockwise break $u_i$. Delete $x$ and reverse
the remainder. In the uncontracted coordinates any clockwise break
differs from $U$ only by the blue exit at its break position.
Every label above such a row also occurs at $U$, and none is $1$.

If options occur in zero or at least two rows, apply
\lem{lem:returns}\blabel{\ref{it:entry}} to the remaining path
starting at $(y,A)$. It ends over $u_i$. If just one row has
options it is $u$, and
\lem{lem:returns}\blabel{\ref{it:single}} ends at an option
there provided $y\ne u$ or $u$ is an end row. Here $u$ itself
is a clockwise break, so this end also transfers to $U$.
In fact $y=u$ requires $q=1$ or $g=2$, by the construction above.
For $q=1$
the only possible break is $u$. For $g=2$ the first position
has its blue exit and the step to $2$; the second has two
labels to $1$ and possibly one blue exit. After $x$ is removed
this gives either $u$ alone or a three-vertex path with $u$ an
end. This covers the last possibility.

\casehead{The final two changes}
Take $d$ in~\eqref{eq:V} to be the ending label just found. From
$(U,d)$ change the break position to enter the reverse of the
listing just constructed. At $(y,A)$ traverse the path through
$W^-$, using the two transfers at $m$ to finish at $(x,A)$.
Append $(x,m)$. These are all the states, since over $x$ only the
two universal labels occur. The last two changes are at the
original $1$ and $k$ and the first of these gives the required
mark. This proves the two-position case of \prop{prop:C}.

\section{Internal exits on a full line}\label{sec:internal}

We next prove \prop{prop:C}\blabel{\ref{it:c2}}. We may again
assume simple choices. Choose an internal exit $e$ at $t$, and
make $[1,t]$ roots. The exterior line has two right exits, the
original $a:k\toarc0$ and the closing arc $b:k\toarc1$.
In every row the prefix has its ordinary ends $\LL,\RR_e$.
List the exterior from left to right through $b$. In its final row
the label $f:t\toarc t+1$ closes the prefix at $1$. We would like
to enter this row at $\RR_e$ and use \lem{lem:ER}. This is immediate if
the number of exterior rows is even. For an odd number it suffices
to find two consecutive earlier rows which together take one
ordinary end to the other instead of returning to the same end.

For example, suppose the two rows have a third common state $D$,
with listings from $\LL$ to $D$ in one and from $D$ to $\RR_e$
in the other. Joining at $D$ changes the effect of the pair from
$\LL\fromto\LL$ to $\LL\fromto\RR_e$ on the prefix. An inward
state at a new common exit will serve as $D$. The following lemma
lets us put the two rows next to each other.

\subsection{A prescribed pair of exterior rows}
\begin{lemma}[Two consecutive rows using the true exit]\label{lem:markedpair}
Suppose $k-t\ge2$. Make $k$ a further root and let $l,u$ be
the left and right states of the line on $[t+1,k-1]$. For any
neighbour $q$ of $u$ the exterior has a listing from left to
right through $b$ containing the successive rows $(q,a),(u,a)$.
\end{lemma}
\begin{proof}
Order the smaller line from $l$ to $u$ by induction. At $k$ the
choices $a,b$ are universal, and the required initial state is
$(l,d)$ for $d:k\toarc k-1$. Remove the row $u$ for now and
set aside the single vertex $(l,d)$.

We want to reach the set-aside vertex from $(q,a)$ using every
remaining row. For \lem{lem:returns} we must first check that the
remaining options, if any, are connected. Indeed, an option
present over $u$ must itself be a label to a root other than $k$.
It is then present throughout the remaining rows and connects
all other options there. Otherwise each original option avoids
$u$ and its support connects to $l$ by setting left steps in increasing order.
For $d$ this operation now stops at a neighbour of $l$. Such a
neighbour replaces one step by a label to an earlier vertex or
a root other than $k$; changing it to a later vertex of the line
would have made a cycle. Two such neighbours are adjacent if
their changes are at the same position, and otherwise are joined
by making both changes. All trajectories in these neighbours
avoid $k$, so they also carry every other option. This proves the
connectedness assertion after the two omissions.

By \lem{lem:returns}\blabel{\ref{it:entry}}, from $(q,a)$ we can
finish over $l$ unless just one row $h\ne l$ has options. In this
case $d$ was the only option and its original support was $l,h$.
Thus $h$ is a neighbour of $l$. If the changed position $i$ were
not first, its new label would bypass $i-1$ by simplicity of the
original choices. Changing $i-1$ to point to $i$ would give a third
row supporting $d$. Hence $h$ uses an alternative root label at
the first position. Put $h$ second in the smaller listing by
merging these two left exits and expanding them back. For at least
two positions, $q$ is neither $l$ nor $h$, since these differ
from $u$ everywhere. Use a perimeter from $q$ to the upper end
and back, then snake down to $l$. For a single position the
rows are just $l,h,u$, since only one label points to $k$. If
$q=l$, turn at $h$ with the option inserted; if $q=h$, traverse
its clique and then the one at $l$.

In all cases the last vertex over $l$ can be followed by $(l,d)$,
since choices over $l$ form a clique. Append $(l,d)$ and reverse.
The path now starts at the required left state and ends at $(q,a)$.
Continue to $(u,a)$ and visit all remaining vertices over $u$,
ending at $(u,b)$.
\end{proof}

Whenever the two rows in \lem{lem:markedpair} have a common new
prefix exit at $i$, use the corresponding inward state as their
join. Each ordinary end has a listing to this inward state:
use \lem{lem:inward} for $1<i<t$, or the induction hypothesis
and \lem{lem:duplicate} at the endpoints. This gives the desired
change of orientation. The following choices of $q$ suffice.
\begin{enumerate}
\item With two internal exits take $t$ the earlier and change $u$
at the later one to its exit. The label $f$ is an exit in both rows.
\item For a jump $i\toarc d$ with $i\le t$ and $d\ge t+2$, use
this jump as the common exit. If $d=k$ take any $q$; otherwise
change $t+1$ in $u$ to its left step.
\item For a forward jump within $[t+1,k]$, change $u$ at its tail
to this jump. Both rows again make $f$ an exit.
\end{enumerate}
Each case has $k-t\ge2$. If a jump lies wholly in $[1,t]$ and
$t$ is the sole internal exit, the last row alone suffices:
it retains that jump and has no internal exit, since the exterior
there leads to $1$. Use \sect{sec:twoends} from $\LL$ or
\lem{lem:ER} from $\RR_e$. In the remaining cases the only
possible forward jumps have head $t+1$ and tail less than $t$.

\subsection{No forward jumps}
First suppose there are none. Instead of altering a pair of rows,
we use the internal exit to separate two independent intervals.
Delete $e$ temporarily and set aside
$\EE$. Without $e$ the only state not using the left exit at $1$
is $\RR$, since the first departure from right steps cannot go
backwards. With $1$ fixed at its exit, list $[2,k]$ from left to
right using $a$ and with $b$ deleted. Restore $b$ as a copy of
$a$ except at the last state, as in \sect{sec:paths}. Change $1$
to its right step, arriving at $\RR$, and then change $t$ to $e$.

The layer with $e$ fixed is a product $X\square Y$ of full lines
on $[1,t-1]$ and $[t+1,k]$: no forward jump crosses $t$, and an
arc from the suffix into the prefix always leads to a root.
Write $a',b'$ for the right states of $Y$ through $a,b$.
By \lem{lem:duplicate} there is a cycle through $Y$ containing
$a'b'$; there are at least three states, even for a single
position. There is also a listing from its left state ending
$a',b'$ by expanding the right exit.

Order $X$ from right to left. Its second state must change the
first position to the left exit, since every other change at
the right state would create a cycle. We entered over the first
state at $a'$. Go to the left state of $Y$ by induction, cross
to the second state of $X$, and take the listing ending $a',b'$.
Insert the subsequent $Y$ layers successively by square splices
of the cycle, first at $a'b'$ and then alternating this edge with
any other cycle edge. Each next edge remains in the most recently
inserted layer. We still end over the second state at $b'$.
Changing $t$ to its right step gives exactly the reserved $\EE$.

\subsection{Cycles ordered by the first departure}
We shall need a cyclic order in which all states leading from
the first vertex to a blue exit occur consecutively. With no
forward jumps, the first deviation from the right steps determines
the colour. This observation will be used again in \sect{sec:cross}.

Colour the exits of a shorter full line red or blue. Suppose there
are no forward jumps and no parallel copies of right steps between
nonroots. Let the ordinary left exit be red and the ordinary
right exit blue, with at least one additional blue exit.
Distinguish the ordinary right exit even from other blue labels
at the last position.

\begin{lemma}[A cycle in two colour intervals]\label{lem:colourcycle}
There is a Hamilton cycle starting at the right state $u$, followed
by the blocks of additional blue exits in decreasing order of
position, then the blocks of red exits in increasing order of
position. A block consists of all states whose first departure
from the ordinary right steps is the indicated exit. Additional
exits of the same colour at the same position are treated as
one block. The final row of the last blue block has
all trajectories ending at blue.
\end{lemma}
\begin{proof}
A first departure to an earlier nonroot would create a cycle.
Merge duplicate exits of each colour at a given position for now,
keeping the ordinary right step separate. In the block at $j$
the earlier steps point right and $j$ takes the indicated exit,
so the suffix is a shorter full line. Denote its right and left
states by $A_j,B_j$ within the block; allow an empty suffix.

From $u$ enter the first blue block at $A_j$ and traverse to $B_j$.
To enter the next blue block at $i<j$, change $i$ to its exit.
The new suffix is at the inward state through $j$. List from
there to $B_i$. Continue to the red exit at the first position.
If the last blue exit was there too, the suffix is already all
left; otherwise it is inward through that blue exit. In this
first red block finish with the suffix inward through the next
red exit, or all right if there is none. Changing the earlier
red exit back to its right step now enters the next red block
at its left suffix. Continue in this way and return from the
last right suffix to $u$. In each transfer only the exit label
at the departing or arriving position is changed.
All required nonempty suffix listings are given by
\lem{lem:inwardpair}. In particular, when positions agree the
two labels in question are distinct: they have opposite colours,
or one is a step to the preceding fixed position, or one is the
distinguished right exit. The case of a single position is just
a clique. The final blue block ends with its suffix pointing
left towards its blue exit. Restore copies by runs around the
cycle. This does not change the colour of a first departure,
nor the colours of trajectories at the end of the blue interval.
\end{proof}

\subsection{Forward jumps ending at the boundary vertex}
It remains to suppose that at least one jump occurs and all such
jumps end at $t+1$. End the exterior listing in two consecutive
right rows $A,B$ using $a,b$, respectively, by expanding the
terminal exit. For an odd row count the ordinary alternation up to
this pair arrives at $\RR_e$ in $A$. In $A$ every jump to $t+1$
is an exit, while in $B$ it points to $1$. In particular $f$ is
an exit in $A$ and closes the prefix in $B$.

In $B$ the only state without the left exit at $1$ is $\RR_e$.
Cross to this state, then change $1$ to the exit. Call the new
state $C$, and let $E$ replace $e$ there by $f$. The remaining
task in $B$ is a path $C\fromto E$ in the layer $M$ with $1$
fixed at the exit, starting at the just reached $C$. On $[2,t]$
this is a full line with two right exits $e,f$, identical in
$A,B$ as a graph on labels. By \lem{lem:duplicate} there is such
a path. We shall insert the unused part $A'=A-\{\RR_e\}$ by a
square splice into this path. Thus we need a cycle on $A'$ and a
$C\fromto E$ path in $M$ with a pair of matching edges. The first
choice determines how to find them.

\casehead{There is a jump from $1$}
Over $M$ in $A'$ the two universal first labels are the left
exit and this jump. The option $1\toarc2$ was removed at $C$
and occurs at $E$. Its remaining support is connected to $E$:
first set $t$ to $f$, then take the right steps from $t-1$ down
to $2$. Each changed suffix leads to the exit, and $C$ is avoided.
Order $M$ from $C$ to $E$. By the perimeter or return construction
in \lem{lem:returns}\blabel{\ref{it:ret}} there is a path between
the two universal vertices at $C$: if the support has size one,
its unique row is $E$. The path starts along the first edge
of the $M$ order on the left-exit rail, since $C$ has no option.
Close it by the edge over $C$. Its first edge matches the one in
$B$, giving the splice. This includes $t=2$.

\casehead{There is no jump from $1$}
Make $t$ a root in $A$. The line $G$ on $[1,t-1]$ has ordinary
right exit to $t$ and an extra exit at every tail of a jump to
$t+1$. Colour these extra exits blue and the left exit red.
Use \lem{lem:colourcycle}. The neighbours of the right state $u$
on this cycle are $v$, which changes $1$ to the left exit, and
$w$, which changes the last extra tail to its blue exit. Deleting
$u$ leaves an order from $v$ to $w$.

Over that order the universal choices at $t$ are $e,f$. The other
choices are backward labels whose heads avoid $t$. Their supports
connect to the left state $l$ by setting left steps in increasing
order. The omitted row $u$ had no option. The step $d:t\toarc t-1$
is possible both at $l$ and after changing an extra tail at $l$
to its blue exit. Apply \lem{lem:parity} from $(v,f)$ to $(w,f)$
with a marked edge at $l$ between $d$ and one of the two universal
choices, say $\alpha$. Complete the cycle of $A'$ through $(u,f)$,
the only unused vertex, since $(u,e)$ was the entrance.

For the corresponding $M$ path in $B$, delete $\alpha$ and take
the left-to-right listing through the other right exit. The
$\alpha$ layer alone is a full line on $[2,t-1]$, listed from
right to left. Join these paths at the right by $CE$ and at the
left by the marked edge $d,\alpha$ over $l$. Removing $CE$ gives
the required path containing the mark. Splicing at it completes
the two rows. This proves \prop{prop:C}\blabel{\ref{it:c2}},
and with \sect{sec:twoends} also~\blabel{\ref{it:c1}}.

\begin{remark}
For a simple full line with a closing label and $k\ge3$, the
condition just proved is necessary as well. Without a forward
jump or an internal exit the right state has only one neighbour,
obtained by changing $1$.
It must be an end of any listing, and is neither $\LL$ nor $\EE$.
\end{remark}

\section{A line without a right exit}\label{sec:oneend}

We turn to \prop{prop:C}\blabel{\ref{it:c3}}. Let $t$ be the last
exit position, so $1<t<k$, and denote an exit there by $e$.
Make $[1,t]$ roots and list the exterior rows $y_1,\ldots,y_N$
from left to right through $k\toarc1$. Every projected prefix
is full via $e$. In $y_N$ the label $f:t\toarc t+1$ closes the
prefix at $1$. Write $R$ for the prefix right state through $e$.

Throughout the proof of this case we retain \emph{all} exterior labels.
When simplifying, we suppress only parallel copies with tails
in $[1,t]$ and equal heads in the original line, retaining all
designated labels and any extra copies specified in the case at
hand. This does not alter $N$. We restore the suppressed copies
by runs after obtaining the full listing, as explained after
\prop{prop:C}. In particular, when $t=2$ the left step at $t$
and $f$ are distinct labels even if both project to $1$.

The parity calculation is the same as in \sect{sec:internal}.
Each completed row interchanges the two prefix ends. If the last
row admits either start we are done; otherwise we must control
which end arrives there.

If there is another internal exit before $t$, or a forward jump
wholly inside $[1,t]$, the last prefix satisfies one of the two
parts of \prop{prop:C} already proved. Thus we may alternate prefix
listings between $\LL$ and $R$ up to the last row, then go from
$\LL$ to the break at $1$ by those parts, or from $R$ by
\lem{lem:ER}. Even without either condition the latter finish works
when $N$ is even. Henceforth
\begin{equation}\label{eq:residual}
 \begin{gathered}
  1,t\text{ are the only exit positions},\qquad N\ge3\text{ is odd},\\
  \text{no forward jump lies wholly in }[1,t].
 \end{gathered}
\end{equation}
Indeed there are at least two exterior rows, the left and right
states, so an odd row count is at least three. We will either
change the traversal of the last pair, exploit a repeated first
choice, or change the traversal of the first pair.

\subsection{The final two rows}
Suppose there is no jump from $i<t$ into the exterior. In particular
this applies when there are no forward jumps at all. Simplify
the original prefix choices. In both $A=y_{N-1}$ and $B=y_N$
the only prefix state
not using the first exit is $R$, by first departure from the
right steps. Write $C$ for $R$ with $1$ changed to its exit.
Ordinary alternation until the last pair reaches $R_A$. Use
\[
                R_A,\ R_B,\ C_B,\ C_A .
\]
With $1$ fixed at the exit, traverse $[2,t]$ in $A$ from $C_A$
to $\LL_A$ by induction. Cross to $\LL_B$. In this last row
with $1$ still fixed, $e,f$ are two right exits of $[2,t]$.
Delete $e$, list to the right state through $f$, and restore the
$e$ copies of $f$ except at the last state. This omits exactly
$C_B$ and ends at the required $\EE$. The construction includes
$t=2$, with a clique on the last coordinate.

\subsection{Two labels with a common head at the first position}
We may now suppose some $i<t$ has a jump into the exterior.
By hypothesis there are at least three first labels. If one
points beyond $t$ we defer that case to \sect{sec:firsttwo}. Otherwise
the only first heads are $0,2$, one of them repeated.

\casehead{Two exits at $1$}
Keep two of these and one step to $2$. With $1$ made a root,
$[2,k]$ is full via its two ends into $1$. Its left-to-right
listing supports both first exits. The option $1\toarc2$ is
possible exactly when $2$ reaches the exit at $t$. Its support
is connected: set $t$ to $e$, correct $t-1,\ldots,2$ to point
right, then correct $t+1,\ldots,k$ to point left. At every change
the corrected vertex leads to $t$, so the option is preserved.
At least two rows support it: with $2,\ldots,t$ as above, take
the suffix all left or all right through $k\toarc1$. Apply
\lem{lem:parity} with the prescribed exit at both ends.

\casehead{Two steps from $1$ to $2$}
Keep the exit and two steps $a,b$ to $2$. In any projected prefix,
write $C$ for the state taking the first exit and otherwise pointing
right through $e$, and $R_a,R_b$ for its two alternatives at $1$.
We claim a listing $\LL\fromto R_a$ containing $R_bR_a$.
We shall use the marked edge to take three states out of the
last row, visiting them from the preceding one.

Partition the states according as the trajectory from $2$ avoids
or uses $e$. If it avoids $e$, the first exit is forced. Redirect
$e$ to $2$ on the line $[2,t]$ rooted at $1$. This gives exactly
the avoiding class, with $e$ as closing label. By \lem{lem:partial}
list it from $\LL$ to a clockwise break. Changing its one missing
clockwise choice gives $C$ after restoring the head of $e$:
the changed choice is either $e$ itself or a right step.

In the second class $t$ takes $e$. Redirect labels to $1$ instead
to $2$ on $[2,t-1]$, which selects precisely the rows in which
$2$ reaches $t$. This is a one-ended line in reverse, so it admits
a listing from its right state by \lem{lem:partial}. All three
first choices are possible over each row. Over the initial row
use $C,R_b,R_a$, and insert the next triangle on $CR_b$ by matching
transfers. Insert each further triangle on an edge of the preceding
triangle path. This proves the claim without changing $R_bR_a$.
For $t=2$ the avoiding class is the clique of second labels to
$1$, entered at the left step, and the second class is just the
triangle $C,R_b,R_a$.

Use the claimed paths alternately through $y_1,\ldots,y_{N-1}$.
They end at $\LL$ in $y_{N-1}$. In $y_N$ all exterior heads
lead to $1$. Hence $2$ can reach $e$ only along the ordinary right
steps, by~\eqref{eq:residual}. The second class in this last row
is just the triangle. Insert it at $R_bR_a$ in $y_{N-1}$.
Cross from $\LL$ to $\LL$ as before. What remains in $y_N$ is
the first-exit layer with $C$ omitted. Delete $e$ and restore it
except at the final state through $f$, just as in the preceding
subsection. This finishes the listing.

\subsection{The first two rows}\label{sec:firsttwo}
We may now assume~\eqref{eq:residual} and a jump from $1$ into the
exterior. Simplify the original prefix choices as above. Write
$X=y_1$ and $Y=y_2$ for the first two exterior rows. Instead
of returning to the left state after these two rows, we want to
finish at the right state. In other words, it suffices to list
their union with ends
\begin{equation}\label{eq:firstpair}
                         \LL_X\fromto R_Y .
\end{equation}
Indeed $N-3$ is even. After the pair, the rows from the third
through the penultimate one return us to $R$; the final row
can then be traversed by \lem{lem:ER}. This also covers $N=3$,
when the pair is followed immediately by the final row.

In $X$ every prefix label into the exterior points to $t$.
The first exterior change cannot point to a later position,
since all other exterior steps point left. Thus in $Y$ some
projected labels may instead point to a single $h<t$;
all others are unchanged. In particular no new
exit appears. If the two projections are identical, the prefix
has a triangle over the right steps through $e$ from the three
first choices. Apply \lem{lem:parity} to its doubled listing
from $\LL$ to $R$. If $t\ge3$ and an original label $t\toarc1$
exists, use \sect{sec:twoends} in $X$ with the jump $1\toarc t$
and this closing label, then \lem{lem:ER} in $Y$ from the same
break. In what follows we consequently assume that some head
changes and, for $t\ge3$, that the original label $t\toarc1$
is absent.

\section{Two cycles with a strip of triangles}\label{sec:corridor}

In the first pair of rows the projected heads of several labels
can change at once. We shall need to leave the first row at a
specified state, or to return to it after one state has already
been used. The graph that occurs has two choices everywhere and
a third on an interval of a cycle. We give the path construction
here, independently of the parent assignments. The letters
$X,A,P$ denote the three choices.

\begin{lemma}[Prescribed ends with one possible deletion]\label{lem:corridor}
Let $M$ contain a Hamilton cycle $0,1,\ldots,N-1,0$, and let
$2\le s<N$. Put the letters $X,A$ at every position and $P$ at
$0,\ldots,s-1$. Make each position a clique and match equal letters
along edges of $M$. Denote the resulting graph by $K$. If $s=2$
and $N$ is even, suppose also that $M$ is nonbipartite.
\begin{enumerate}
\item\label{it:any} There is a listing from $X_u$ to any other
vertex of $K$.
\item\label{it:puncture} In $K$, or in $K-X_u$ with
$u\notin\{0,s-1\}$, there is a listing from $P_0$ to each of
\[
              X_0,\quad A_0,\quad
              P_j\quad(1\le j<s,\ j\ne u).
\]
In the unpunctured case the exclusion $j\ne u$ is unnecessary.
\end{enumerate}
\end{lemma}
\begin{proof}
Call $0,\ldots,s-1$ the triangle strip and the remaining positions
the ordinary strip. We call edges within a position horizontal
and edges between positions transfers. First observe that an interval of full triangles
admits a listing between any two distinct vertices. For distinct
positions traverse the interval between them by clique paths with
prescribed ends, as in \sect{sec:paths}. Extend beyond it by
inserting the next triangle on a horizontal edge of its predecessor,
using the two matching transfers. For two ends at one position
start with the three-letter path there and use its two edges to
extend in the two directions.

\casehead{Arbitrary other end}
Suppose both ends are on triangles. We can keep a horizontal $AX$
edge at one extreme triangle. If one extreme is unused initially,
extend to it by inserting always on an edge other than $AX$:
the new path on the three letters then retains $AX$. If the ends
coincide in position and both extensions are needed, use the
non-$AX$ edge for one of them. For ends at opposite extremes
start at the prescribed $X$ with $X,A,P$. The remaining full
triangles can reach the other prescribed end unless there is just
one remaining triangle and its end is $P$. In that case take
$X,P,A$ and $A,X,P$. Replace the retained $AX$ edge by the
perimeter through the ordinary strip.

From a vertex of an ordinary interval we may instead leave at
either chosen extreme after covering the interval: follow its
rail to the opposite extreme, cross and return, then snake through
the remaining positions. For one end on a triangle, use this to
enter the triangle strip at the extreme not carrying that end.
For two different ordinary positions cut the ordinary strip between
them, and cover the two parts outwards to the two triangle extremes.
In each case join by the triangle construction. For ends at one
ordinary position traverse the ring by consecutive clique paths,
matching at each transfer. The ordinary positions prescribe
alternating letters, and the $s\ge2$ triangles bridge the resulting
pair of labels. Open this cycle on the horizontal edge at the
given position. This proves~\blabel{\ref{it:any}}.

\casehead{Ends $P_0,P_j$}
Call the deletion of $X_u$, if made, a puncture. A traversal of
the ordinary strip by consecutive clique paths matches to letters
$\alpha$ at $0$ and $\beta$ at $s-1$. If an ordinary position is
punctured, use $A$ alone there and choose the other passes to
match. Without an ordinary puncture either $\alpha$ may be chosen.
For full triangles, join $P_0$ to $\alpha_0$ in the strip
$0,\ldots,j-1$ and $P_j$ to $\beta_{s-1}$ in $j,\ldots,s-1$.

If $0<u<j$, choose $\alpha=X$. Start with $P_0,A_0,X_0$ and
insert triangles towards $j-1$, preserving the $AP$ edge on
the advancing triangle by inserting on its other edge. At the
puncture use this $AP$ edge to insert the two surviving letters.
Subsequent triangles may be inserted on any available horizontal
edge. If $j<u<s-1$, enter the puncture from the $j$ side on $A$
and leave on $P$. The two nonempty full intervals on either side
connect $P_j$ to the outgoing $A$ and the incoming $P$ to
$\beta_{s-1}$, even for an interval of one triangle.

\casehead{Ends $P_0,Z_0$ for $Z\in\{A,X\}$}
Write $Z'$ for the other ordinary letter. We construct a cycle
containing $P_0Z_0$ and open it at that edge. In a three-letter
path through position $0$ this edge is present exactly when
one transfer uses $Z'$. If $s\ge3$ and all triangles are full,
choose the outgoing letter at $0$ different from $\alpha$ and
so that one of the two is $Z'$. The remaining $s-1$ triangles
bridge to $\beta$.

For a punctured triangle require entrance on $A$ and departure
on $P$ in increasing order. If $u=1$ take $\alpha=X$ and use
$X,P,A$ at $0$, keeping both possible marks. If $u>1$ take
$\alpha=Z'$ and leave $0$ on $P$, using the intervening full
triangles to reach $A$. After $u$ a nonempty interval of triangles
bridges $P$ to $\beta$.

For $s=2$ and no puncture take $\alpha=Z'$ and transfer between
the triangles on $P$. With a puncture and $N$ odd, the $N-3$
ordinary two-letter passes give $\alpha=\beta$. Use $P$ between
the triangles if this common letter is $Z'$, and use $Z'$ otherwise.

\casehead{Two triangles, an ordinary puncture and even $N$}
The preceding construction with two triangles can fail when the
two letters forced by the ordinary strip differ. A chord lets us
close a cycle before inserting the third letters.
Choose a chord $ij$ of $M$ with endpoints of the same parity.
Without such a chord the parity of the indices would bipartition
$M$. Each $i$--$j$ arc of the cycle has positive even length.
Let $U$ be the arc containing $u$, choosing the one without the
edge $01$ if $u$ is a chord endpoint. Denote the other arc by $T$.

Temporarily omit $P_0,P_1$. Snake along $U$, visiting $A$ alone
at $u$ and both letters elsewhere. Choose the orientation to match
$A$ at the puncture. The number of two-letter passes is even,
so the starting and finishing letters agree. Close this path by
the corresponding chord. At a full chord endpoint $d$, replace
its horizontal edge by the perimeter through the positions strictly
inside $T$. This uses every cut of $T$ except the one incident
with its other endpoint, where a cut means the pair of matching
edges between consecutive positions.

If $01$ belongs to $U$, then $u$ is not a chord endpoint. Choose
$d$ outside $\{0,1\}$, possible since the chord endpoints have
the same parity. Both special horizontal edges remain. Insert
$P_0,P_1$ in their respective horizontal edges. If $01$ belongs
to $T$, choose the endpoint \emph{other} than $d$ outside
$\{0,1\}$, choosing it to be $u$ if $u$ is a chord endpoint.
Now $d$ is full and the perimeter uses both matching edges across
$01$. Replace $Z_0Z_1$ by $Z_0,P_0,P_1,Z_1$.
Figure~\ref{fig:chord} illustrates this second case. Here $U$
runs from $2$ to $6$ through the puncture at $5$ and $d=2$.
The positions strictly inside $T$ are $1,0,7$ in that order. Both constructions
keep $P_0Z_0$, as required.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.1cm,y=.75cm,font=\small,
  dot/.style={circle,inner sep=1.7pt,fill=inkblue},
  pass/.style={draw=inkblue,thick,line join=round},
  ins/.style={draw=ochre,thick,line join=round}]
\begin{scope}
 \draw[pass] (0,0)--(1,0)--(1,1)--(2,1)--(2,0)--(4,0)--(4,1)
   to[out=155,in=25] (0,1);
 \draw[ins,densely dashed] (0,1)--(0,0);
 \foreach \i/\j in {0/2,1/3,2/4,3/5,4/6}{
   \node[dot] at (\i,0) {};
   \ifnum\i=3 \draw[gray] (\i,1) circle[radius=2.0pt];
     \else\node[dot] at (\i,1) {};\fi
   \node at (\i,-.5) {$\j$};}
 \node at (-.54,0) {$A$};\node at (-.54,1) {$X$};
 \node at (2,2.15) {$U$};
\end{scope}
\draw[-{Stealth[length=1.7mm]}] (4.75,.55)--(5.8,.55);
\begin{scope}[shift={(7,0)}]
 \draw[pass] (0,1)--(1,1) (2,1)--(3,1)--(3,0)--(0,0);
 \draw[ins] (1,1)--(1,2)--(2,2)--(2,1);
 \foreach \i/\j in {0/2,1/1,2/0,3/7}{
   \node[dot] at (\i,0) {};
   \node[dot] at (\i,1) {};
   \node at (\i,-.5) {$\j$};}
 \foreach \i in {1,2}\node[dot,fill=ochre] at (\i,2) {};
 \node at (-.54,0) {$A$};\node at (-.54,1) {$X$};
 \node at (-.54,2) {$P$};
\end{scope}
\end{tikzpicture}
\caption{The chord $26$ when $N=8$ and $X_5$ is missing.
Replace the dashed edge at position $2$ by the path on the right.
The new cycle contains $P_0X_0$.}
\label{fig:chord}
\end{figure}

\section{Simultaneous changes of projected heads}\label{sec:cross}

We finish the proof of~\eqref{eq:firstpair}. Recall that $X,Y$
are neighbouring exterior rows, and the changed projected heads
are $t$ in $X$ and $h<t$ in $Y$. We call a label with tail in
$[1,t]$ and original head greater than $t$ a \emph{crossing}.
The step $t\toarc t+1$ is included. A trajectory started at a
root is understood to reach that root immediately.

There are three cases. An interior crossing gives the strip of
triangles in \sect{sec:corridor}; we shall use its freedom at
one end to join a path in $Y$. With crossings only at the two
ends, the interior assignments are identical in $X,Y$. If some
first crossing changes head, we list the choices over each such
assignment. If only crossings from $t$ change head, we insert
the newly available states into two copies of a common listing.

\subsection{A crossing at an interior position}
Suppose first that such a label exists. In particular $t\ge3$.
For $I=X,Y$ write $D_I$ for the states over $I$ with $t$ using
its true exit $e$, and $U_I$ for the rest. The two genuine exits
are at $1,t$, so in $U_I$ the first exit is forced. With it
fixed and $e$ deleted, the line on $[2,t]$ has a listing from
left by \lem{lem:partial}. Our order will start with $U_X$.
The problem is to fit $D_X$ around a listing of $Y$ ending at $R_Y$.
Traverse $U_X$ in this way, and write $u$ for its final restriction
to $[2,t-1]$. We may now change $t$ to $e$.

\casehead{A cycle on the interior positions}
Make $1,t$ roots in $X$ and let $G$ be the assignment graph
on $[2,t-1]$. Its left and right states are $l,r$.
Colour the exits to $1$ red and those to $t$ blue. All crossings
in this interior are extra blue exits, including any parallel
to the ordinary last step. There are no forward jumps in the
interior. Apply \lem{lem:colourcycle}, beginning at $r$.
The rows where $2$ reaches $t$ form an initial interval
$0,\ldots,s-1$ in the resulting cyclic order, with $r$ at $0$.
Indeed $r$ and precisely the blue blocks have this property.
There is an extra blue exit and an ordinary red exit, so
$2\le s<|G|$. At both $0$ and $s-1$ \emph{all} trajectories end
at $t$. Thus $u$ is neither of these positions: the backward
head used by $t$ at the end of $U_X$ had to reach $1$, and
$t\toarc1$ itself is absent. Also $G$ contains a triangle:
at an extra blue exit vary its label and the two ordinary steps
with the other positions pointing outwards.

Keep just one crossing $J$ from $1$ for the moment, since all
such choices in $X$ point to $t$. Over an interior row $z$, the
vertices of $D_X$ are exactly
\[
 \begin{array}{ccl}
   X_z &:& 1\text{ takes its exit},\\
   A_z &:& 1\text{ takes }J,\\
   P_z &:& 1\text{ takes its step to }2
                 \quad\text{if }2\text{ reaches }t .
 \end{array}
\]
The ordinary right state of the prefix is $P_r$. The vertex
just entered from $U_X$ is $X_u$. We have precisely
the edges needed in \lem{lem:corridor}, with $M=G$. Thus we may
list $D_X$ from $X_u$ to any different vertex. Moreover, with
or without deleting $X_u$, we may list $D_X$ from $P_r$ to
$X_r,A_r$, or $P_z$ for any other blue row $z\ne u$.
In this notation the subscripts are states of $G$, not their
numbers on the cycle. Restore all suppressed choices of $J$
within the path in question by runs, choosing a required copy
at its end if necessary. At most one end prescribes such a choice,
and the possibly omitted $X_u$ does not use one.

\casehead{Opening a listing of $Y$}
With $t$ fixed at $e$, induction on $[1,t-1]$ gives a listing
\[
                     z_1,\ldots,z_m=R_Y
                 \qquad\text{of }D_Y ,
\]
where $z_1$ takes both exits and has all interior steps left.
Every state of $D_Y$ has a copy with the same labels in $D_X$:
reverting the changed heads to $t$ can create no cycle because
$t$ takes $e$. We use only $D_Y\subseteq D_X$ under this
identification of prefix labels, never an inclusion in the opposite
direction or an inclusion between the $U$ layers.

Changing $t$ to $e$ gives every state of $U_Y$ a neighbour
in $D_Y$. Regard this neighbour as its image. Suppose first that
there are at least two images. A listing of $U_Y$ can be chosen
with end images $z_1,z_i$ for $i>1$. Indeed start with the listing
from left already obtained. If both ends map to $z_1$, they
differ only at $t$. Close the listing to a cycle and cut at the
first edge at which the image changes, orienting the remaining
path from the end with image $z_1$. Since $1$ takes its exit in
$U_Y$ whereas $R_Y$ takes the step to $2$, we have $i<m$.

We can therefore list all of $Y$ from $W=z_{i-1}$ to $R_Y$:
go backwards to $z_1$, traverse $U_Y$, rejoin at $z_i$, and
continue forwards. Its last edge is still the one in $D_Y$.
If the $X$ copy of $W$ is different from $X_u$, traverse $D_X$
from $X_u$ to that copy and cross to $W$. This gives~\eqref{eq:firstpair}.

If the copy equals $X_u$, we cannot traverse $D_X$ in one
pass between these ends: the entrance is already the desired exit. Cross directly
to $W$ and use the last edge of the $Y$ path to insert
$D_X-X_u$ (Figure~\ref{fig:puncture}). Indeed, in $X$ the
copies of its ends have the form
\[
                  X_r,P_r;\qquad A_r,P_r;\qquad P_z,P_r .
\]
In the last case a single interior step of $r$ was changed while
$2$ still reached $t$. This can only be a change to an extra
blue exit, since a backward step to an interior vertex would
form a cycle, and an exit at $1$ would be red. Every trajectory
of $z$ then reaches $t$, so $z\ne u$. The second assertion of
\lem{lem:corridor} supplies the path for the insertion between
the two copies, with matching exterior transfers at both ends.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,
  point/.style={draw=inkblue,rounded corners=1.5pt,fill=white,
    minimum height=6.4mm,inner xsep=4pt,minimum width=12mm},
  route/.style={-{Stealth[length=1.7mm]},inkblue,line width=.7pt},
  exteriorstep/.style={-{Stealth[length=1.7mm]},ochre,line width=.8pt},
  routeword/.style={above,inner sep=2pt,font=\small}]
\node[anchor=east] at (-.97,0) {$X$};
\node[anchor=east] at (-.97,-1.28) {$Y$};
\node[point] (l) at (0,0) {$\LL_X$};
\node[point] (xu) at (3.54,0) {$X_u$};
\node[point] (w) at (3.54,-1.28) {$W$};
\node[point] (z) at (7.6,-1.28) {$z_{m-1}$};
\node[point] (hat) at (7.6,0) {$\widehat z_{m-1}$};
\node[point] (pr) at (12,0) {$P_r$};
\node[point] (ry) at (12,-1.28) {$R_Y$};
\draw[route] (l) -- node[routeword] {via $U_X$} (xu);
\draw[exteriorstep] (xu) -- (w);
\draw[route] (w) -- node[routeword] {via $U_Y$} (z);
\draw[exteriorstep] (z) -- (hat);
\draw[route] (hat) -- node[routeword] {$D_X-\{X_u\}$} (pr);
\draw[exteriorstep] (pr) -- (ry);
\draw[densely dashed,black!65] (z) -- (ry);
\end{tikzpicture}
\caption{When the copy of $W$ is $X_u$, cross to $W$ immediately.
Replace the dashed edge by a visit to the rest of $D_X$.
The hat denotes the copy in $X$. Vertical arrows change only
the exterior row.}
\label{fig:puncture}
\end{figure}

\casehead{A single image}
If all of $U_Y$ maps to $z_1$, this set is a clique of choices
at $t$. In this event $U_X$ consists of $\LL_X$ alone. To see
this, an original nonlocal backward label at an interior position
would persist in $Y$ and give another image by changing that
position at left. One at $t$ would allow $t-1$ to point right
as well, since the new head of $t$ bypasses $t-1$. With neither
possibility, a path from $t$ to $1$ in $X$ must follow every
immediate left step: a crossing points back to $t$. The original
prefix steps have no duplicates. Cross from $\LL_X$ to $\LL_Y$,
visit its clique, and enter
$D_Y$ at $z_1$. Use the same last-edge insertion, this time with
all of $D_X$. This completes the interior-crossing case.

\subsection{Crossings only at the two ends}
Now no crossing starts strictly between $1,t$. The interior line
$G$ on $[2,t-1]$ is identical in $X,Y$, with absorbing roots $1,t$.
For $t=2$ it consists of one empty assignment. Write $l,r$ for
its left and right states as before. The trajectory from $2$
reaches $t$ only at $r$: the first departure from the right steps
would either reach $1$ or make a cycle. For $t=2$ this means the
step $1\toarc2$ reaches $t$ immediately.

First suppose some crossing $J$ out of $1$ changes its projected
head. Retain one such $J$, suppressing duplicates, and temporarily
omit the unchanged crossings from $1$. Of the crossings out of
$t$, the unchanged ones are loops in both projections. The changed
ones are loops in $X$ and point to $h$ in $Y$; retain one such
label $D$ if any. All repeated labels of a given kind can be
restored by runs in the two-row path, because their two projected
heads agree within each row and neither prescribed end uses them.

The following notation describes the states over $z\in G$.
We omit the subscript when we stay in one interior row. The
centres $X_z,Y_z$ use both exits. Write $A_z$ and $A'_z$ for
their alternatives using the first crossing $J$, whenever valid.
The prime distinguishes the $Y$ copy of a choice from its $X$
copy.
\begin{itemize}
\item In $X$, the state $A_z$ always exists, since $J$ leads to
$t$ and $t$ takes $e$.
\item With $1$ taking its exit, the original backward choices at
$t$ are the labels to vertices reaching $1$ in $z$. They give
matching cliques in the two layers, adjacent to their respective
centres $X_z,Y_z$. The notation $X_z\cdots Y_z$ means a traversal
of both cliques by crossing at one matching label, or the direct
edge if they are empty. At $l$ write $S$ for the same two-clique
segment without the centres, starting at the ordinary left step
of $t$ in layer $X$.
\item In $Y$, if $h$ reaches $t$ there is also $A'_z$ using $J$
and $e$. It is adjacent to $Y_z$ and to $A_z$. If $h$ reaches
$1$ instead, there is $F_z$ using the first exit and $D$, when
$D$ exists. It is adjacent to $Y_z$ and its backward clique.
For $h=1$ we count $h$ as reaching $1$.
\item Only at $r$ there are $B_X,B_Y$ taking $1\toarc2$ and $e$.
The target is $B_Y$. For $t\ge3$ the backward cliques are empty
at $r$, since $t\toarc1$ is absent.
\end{itemize}
Indeed one of the two genuine exits must be used. With that exit
fixed these are exactly the choices avoiding a return to their
own tail. Equal names match over adjacent interior states wherever
both occur.

In the next two subsections $J$ is a changed crossing out of
$1$. We retain a matching edge between the two centres over
$l$ or $r$ to restore the omitted unchanged crossings afterwards.

\subsection{The changed head lies in the interior}
Suppose $1<h<t$. Partition $G$ into $T,V$ according as $h$ reaches
$1,t$, respectively. Corollary~\ref{cor:colour} gives a listing
of $T$ from $l$ to $v$ adjacent to some $w\in V$, and a listing
of $V$ starting at $r$. We do not prescribe the position of $w$
on the latter path.

In $T$ each row admits the path $A,X\cdots Y,F$, omitting $F$
throughout if $D$ is absent. Write $Z=F$ or $Y$, accordingly.
We must start at $S$ and finish at $A_v$. For an odd number of
rows start at $l$ with
\[
                             S,F,Y,X,A
\]
and snake between $A,Z$ along the remaining even number of rows.
For an even number, write $p$ for the second row. Begin with
\begin{equation}\label{eq:two-row}
     S,Y_l,F_l,F_p,Y_p\cdots X_p,X_l,A_l,A_p ,
\end{equation}
deleting both $F$'s if absent. This uses the first two rows
exactly, since $S$ has already covered the backward cliques at
$l$. Snake through the remaining even number as before. Cross
from $A_v$ to $A_w$.

Every row in $V$ other than $r$ has the cycle
$A,X\cdots Y,A',A$. At $r$ the following paths finish at $B_Y$:
\begin{equation}\label{eq:Vfinish}
      A,B_X,X,Y,A',B_Y
        \qquad\text{or}\qquad
      A',Y,X,A,B_X,B_Y .
\end{equation}
Let the order of $V$ be $z_1=r,\ldots,z_b$ and write $w=z_j$.
For $j>1$ use the cycle at $w$ minus its $AA'$ edge, from $A$ to
$A'$. Insert the cycles at $z_{j+1},\ldots,z_b$ by successive square
splices, first on $AX$, then alternating with $YA'$. Continue
from $A'_w$ by alternating paths between $A',A$ through
$z_{j-1},\ldots,z_2$, and use the appropriate finish in
\eqref{eq:Vfinish}. For $j=1$ start with the first path in~\eqref{eq:Vfinish}.
Insert the subsequent cycles into it, starting on $YA'$ and
alternating with $AX$. These splices require no
matching of backward choices between different interior rows.
In every case the edge $X_rY_r$ survives.

\subsection{The changed head is the first vertex}
Suppose $h=1$. There is no $A'$. If $t=2$, the backward cliques
are singletons and the whole listing is
\[
                   S,F,Y,X,A,B_X,B_Y
\]
with $F$ omitted if absent. Otherwise order $G$ from $l$ to $r$
by induction. It has at least two states because the interior
is nonempty. If $|G|$ is odd, start at $l$ with $S,F,Y,X,A$.
If $|G|$ is even and at least four, use~\eqref{eq:two-row}.
In both cases alternate the ordinary $A,Z$ paths in the intervening
rows. There are an odd number of these, so enter $r$ on $Z$ and
finish with $F,Y,X,A,B_X,B_Y$, again omitting absent $F$'s.

For $|G|=2$ use the following paths according as $D$ is absent
or present:
\[
\begin{aligned}
 & S,Y_l,Y_r,X_r,X_l,A_l,A_r,B_X,B_Y ;\\
 & S,F_l,F_r,Y_r,Y_l,X_l,A_l,A_r,X_r,B_X,B_Y .
\end{aligned}
\]
Thus the edge $X_rY_r$ survives except in the last path, which
keeps $X_lY_l$ instead.

\casehead{Restoring unchanged first crossings}
Each such label $J_0$ points to $t$ in both projections. Its
states are exactly two copies of $G$, since $t$ must take $e$.
At the retained centre edge over $r$ or $l$, switch the first
label to $J_0$, take the interior listing to its other extreme,
change exterior layer, and return along the other copy. Change
the first label back. This works also for the empty interior.
The two-layer insertion covers exactly the states with first
label $J_0$; restore further copies by runs. This proves~\eqref{eq:firstpair}
when some crossing out of $1$ changes its head.

\subsection{Only crossings from the last vertex change}
Suppose instead that all first crossings continue to point to $t$.
Retain just one, $J$, in both layers. Some head changes, so there
is at least one new choice $D:t\toarc h$ in $Y$; retain just one
such label. Deleting it leaves two copies of a common full prefix
$H_0$. Only the $Y$ copy has the additional layer using $D$. We first
find a path through this layer. Its two attachments to the $Y$
copy of $H_0$ determine where to cross between the two copies.

If $h=1$, contract $t$ to $1$ with $D$ fixed. The result on
$[1,t-1]$ has closing label $t-1\toarc t$ and only the first
position has an exit. By \lem{lem:partial} it has a listing from
left to the break at $1$. The first end attaches to $\LL_Y$ by
changing $t$, and the last to the state of $H_0$ obtained from $R$
by replacing the first step by its exit. This is a neighbour of
$R$ distinct from $\LL,R$. The same statement holds for $t=2$
with a single contracted state. Apply \lem{lem:chord} to any
$\LL\fromto R$ listing of $H_0$.

Finally let $1<h<t$. There is a listing of $H_0$ ending in the
triangle over the right interior state $r$, with $R$ last.
Indeed traverse the states not using $e$ from $\LL$ as in $U_X$,
ending with interior state $u\ne r$, since the backward head at
$t$ must reach $1$. Change $t$ to $e$. Over $G$ the choices at
$1$ are two universal labels (the exit and $J$), with the single
option $1\toarc2$ at $r$. Order $G$ from $r$ to $l$. Use the
perimeter from $u$ to $l$ and back on the two universal labels,
then snake through the earlier rows down to $r$ and append $R$.
The last three vertices form the claimed triangle.

In the new layer with $D$ fixed, $1$ must exit. On $[2,t-1]$
contracting $t$ to $h$ gives a one-ended line, so
\lem{lem:partial} lists it from left. Attach the start to $\LL_Y$
by changing $t$, and the finish by switching $t$ to $e$. This
last attachment is at a state $V$ of $H_0$ distinct from $\LL$,
since $t$ now uses $e$, and before the final triangle: the
interior cannot have been $r$, since $h$ would have led back to $t$.

Write the common listing as $v_1=\LL,\ldots,v_j=V,\ldots,v_m=R$.
Cross at $v_1$ from $X$ to $Y$, use the new layer to reach $v_j$
there, descend to $v_2$, cross to $X$ and ascend to $v_j$.
If $j=2$, simply cross at $v_j$. The remaining interval
$v_{j+1},\ldots,v_m$ contains the whole
triangle. By \lem{lem:parity} its double admits a listing from
$v_{j+1}$ in $X$ to $v_m$ in $Y$. Restore the suppressed copies
by runs. This proves~\eqref{eq:firstpair} in the last case.

\begin{proof}[Conclusion of the proof]
The listing~\eqref{eq:firstpair} and the alternating listings
of \sect{sec:firsttwo} prove \prop{prop:C}\blabel{\ref{it:c3}}.
The other two assertions were proved in Sections~\ref{sec:twoends}
and~\ref{sec:internal}. Every use of the line theorem in the proof
of \prop{prop:C} was on fewer than $n$ positions. The induction
of \sect{sec:hosts} therefore proves \thm{thm:line} for all $n$.
The projection argument for rooted forests in \sect{sec:projection}
now gives \thm{thm:main}.
\end{proof}

\section*{Formalization}
The proof in this paper is self-contained. Both theorem statements
also have machine-checked proofs in the companion Lean~4.37.0
formalization, which uses the Lean standard library without
Mathlib. In the namespace \texttt{Pivot}, the declarations
\texttt{rootedTreeGrayCode} and \texttt{rootedMultiTreeGrayCode}
give \thm{thm:main} for simple graphs and multigraphs, respectively;
\texttt{lineTheorem} gives \thm{thm:line}.

\section*{Use of generative AI}
OpenAI language models assisted in developing and checking the
argument, drafting the manuscript, and constructing the Lean
formalization.


\begin{thebibliography}{9}
\bibitem{BM}
N.~Behrooznia and T.~M\"utze,
\emph{Listing spanning trees of outerplanar graphs by pivot-exchanges},
in \emph{42nd International Symposium on Theoretical Aspects of
Computer Science (STACS 2025)}, LIPIcs \textbf{327},
Schloss Dagstuhl--Leibniz-Zentrum f\"ur Informatik, 2025, 16:1--16:18.
\href{https://doi.org/10.4230/LIPIcs.STACS.2025.16}{doi:10.4230/LIPIcs.STACS.2025.16}.

\bibitem{bhlr}
M.~Bonamy, M.~Hoffmann, C.~Legrand-Duchesne and G.~Rote,
\emph{A Gray code for arborescences of tournaments},
\href{https://arxiv.org/abs/2603.28614}{arXiv:2603.28614} (2026).

\bibitem{CGS}
B.~Cameron, A.~Grubb and J.~Sawada,
\emph{Pivot Gray codes for the spanning trees of a graph ft.\ the fan},
Graphs Combin. \textbf{40} (2024), no.~4, Paper No.~78.
\href{https://doi.org/10.1007/s00373-024-02808-2}{doi:10.1007/s00373-024-02808-2}.

\bibitem{Cummins}
R.~Cummins,
\emph{Hamilton circuits in tree graphs},
IEEE Trans. Circuit Theory \textbf{13} (1966), no.~1, 82--90.
\href{https://doi.org/10.1109/TCT.1966.1082546}{doi:10.1109/TCT.1966.1082546}.

\bibitem{Knuth}
D.~E.~Knuth,
\emph{The Art of Computer Programming}, Vol.~4A:
\emph{Combinatorial Algorithms, Part~1},
Addison-Wesley, Upper Saddle River, NJ, 2011.

\bibitem{LW}
B.~Liu and D.~Wong,
\emph{Generating pivot Gray codes for spanning arborescences of complete
digraphs and split digraphs in constant amortized time},
\href{https://arxiv.org/abs/2610.37783}{arXiv:2610.37783} (2026).

\bibitem{LWLI}
B.~Liu, D.~Wong, C.-T.~Lam and S.-K.~Im,
\emph{Generating pivot Gray codes for spanning trees of complete graphs
in constant amortized time},
in \emph{Proceedings of the 2026 Annual ACM--SIAM Symposium on
Discrete Algorithms (SODA)}, SIAM, 2026, 833--870.
\href{https://doi.org/10.1137/1.9781611978971.33}{doi:10.1137/1.9781611978971.33}.
\end{thebibliography}
\end{document}